\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Embedding flat orbifolds and Euclidean orbit spaces}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Every complete connected flat or elliptic orbifold of dimension
$d\ge1$ embeds in Euclidean space of dimension polynomial in $d$
with distortion $O(\sqrt{d\log(2d)})$. This proves the polynomial
distortion suggested by Eriksson-Bique. Flat tori already require
distortion of order $\sqrt d$ in the worst case.

For $2\le q<\infty$, Euclidean quotients by closed groups with
solvable identity component embed in $L_q$ with distortion at most
$C\sqrt{1+d/q}\,(\log(ed))^{1/q}$. This has optimal order for
$q\ge\max\{2,\log\log(ed)\}$. For all closed solvable groups,
including disconnected ones, the worst order is $\sqrt{1+d/q}$
for every $1\le q<\infty$. Circle actions alone witness this order.

For every orthogonal representation of a finite simple,
quasisimple or symmetric group the Euclidean distortion is
$O(\sqrt d)$ in polynomial dimension. The key case consists
of unordered samples in $\mathbb R^k$. We test a matching
after adding Gaussian noise. Separating the precision needed
within and between rows gives the same bound for $n$ entries
in equal rows of length at least $(\log n)^{1+\epsilon}$,
for any fixed $\epsilon>0$ and any group of row permutations.

For a finite abelian group of order $m$, the
worst distortion over all orthogonal representations has order
$\sqrt{1+(\log m)/q}$. At $q=2$ this answers the growth question
of Blum-Smith, Derksen, Mixon, Qaddura and Vose.

For round lens spaces of dimension $2d-1$ and group order $m$,
independent uniform weights among the units modulo $m$ attain
the sharp order $\sqrt{1+\min\{d,\log m\}/q}$ simultaneously
for all such $q$ with probability at least $1-e^{-cd}$.

Testing
finite and continuous choices together avoids multiplying
distortions. Compressing the observations and their derivatives
keeps small displacements visible in polynomial dimension.

\end{abstract}

\section{The cost of identifying points}

A flat orbifold looks locally like Euclidean space with
some points identified by symmetries. How many Euclidean
coordinates suffice to record its global distances?
Eriksson-Bique~\cite{eb} gave a bound depending only on
dimension and suggested polynomial distortion. We obtain
polynomially many coordinates and distortion
$O(\sqrt{d\log(2d)})$ in dimension $d$. Flat tori alone
require order $\sqrt d$ in the worst case. The gap is a
factor of order $\sqrt{\log(2d)}$.

The same construction allows any closed group of Euclidean
motions with solvable identity component. This includes all
discrete groups. For targets $L_q$ with $q\ge2$ the gap drops
to a factor of order at most $(\log(ed))^{1/q}$. The key is
to count how many representatives can be distinguished at
one scale inside a ball of comparable radius.

For finite $G\le O(d)$, $2d$ generic max filters already
give a bi-Lipschitz embedding~\cite{cimp,bt}. The distortion
estimate for random filters~\cite[Theorem~32]{mq} depends on
$|G|$. Our dimension bounds hold uniformly in $|G|$.

Where can the extra logarithm enter? After accounting for
commuting motions we pay for the remaining finite choices.
Mar\'oti~\cite{maroti} and Green~\cite{green} allow us to locate
the loss in large alternating factors. Theorem~\ref{thm:factor}
therefore settles the order for all closed solvable groups.
For a different way past the same loss, consider $n$ unordered
points in $\mathbb R^k$. There are $n!$ orderings, but a single
point carries at most $\log n$ units of information about its
label. We use that smaller cost in Theorem~\ref{thm:rows}.
Keeping track of the parity of an ordering then gives
Theorem~\ref{thm:simple} for arbitrary representations of
finite simple groups.

\noindent\begin{minipage}{\linewidth}
Reflect the plane in the horizontal axis. Both arrows on the
right represent the same move in the quotient. Its length is
$h$, just as on the left. For a smooth observation, averaging
over the two lifts cancels the vertical derivative. How can we
retain the length of this move near the fixed axis?

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(290,80)
\put(4,44){\line(1,0){127}}
\put(159,44){\line(1,0){127}}
\put(48,44){\circle*{4}}
\put(48,44){\vector(1,0){24}}
\put(72,44){\circle{5}}
\put(36,31){\makebox(24,9){\small $0$}}
\put(66,51){\makebox(28,9){\small $(h,0)$}}
\put(221,44){\circle*{4}}
\put(221,44){\vector(0,1){24}}
\put(221,44){\vector(0,-1){24}}
\put(221,68){\circle{5}}
\put(221,20){\circle{5}}
\put(226,40){\makebox(14,9){\small $0$}}
\put(228,64){\makebox(45,9)[l]{\small $(0,h)$}}
\put(228,16){\makebox(45,9)[l]{\small $(0,-h)$}}
\put(0,0){\makebox(135,10){\small Along the fixed axis}}
\put(155,0){\makebox(135,10){\small One orbit, two lifts}}
\end{picture}
\end{center}
\end{minipage}\par
A single scale can miss the move. We will let the distance
between the lifts determine when to look more closely.
The argument for this example appears just after
Theorem~\ref{thm:orbit}.

The distance between two orbits is the shortest distance between representatives. For example, identifying \(x\) and \(-x\) in Hilbert space replaces \(\|x-y\|\) by the smaller of \(\|x-y\|\) and \(\|x+y\|\). Choosing signs consistently for all pairs may be impossible. How much distortion must a single Hilbert embedding incur?

Write \(c_2(X)\) for the infimum of the Lipschitz constants of noncontracting maps from \(X\) into real Hilbert spaces. Take \(c_2=1\) on singletons. For a finite group \(G\) the Euclidean contortion \(\Upsilon(G)\) is the supremum of \(c_2(V/G)\) over orthogonal representations on finite-dimensional real spaces \(V\). All logarithms are natural unless indicated otherwise.

Write \(c_q\) for least distortion into a real \(L_q\) space. Let \(\Upsilon_q(G)\) be the supremum of \(c_q(V/G)\) over finite-dimensional real orthogonal representations. In particular \(\Upsilon_2=\Upsilon\).

\begin{statementblock}{Theorem}{orbit}{Finite symmetries}

For every finite group \(G\) acting by isometries on \(X\) with orbits of size at most \(m\), and for \(1\le q<\infty\),

\[             c_q(X/G)\le C\sqrt{1+(\log m)/q}\,c_2(X).\]

For every finite abelian group \(G\),

\[             \Upsilon_q(G)\asymp\sqrt{1+(\log |G|)/q}.\]

One finite subset of a quotient of a real space of dimension \(O(\log(2|G|))\) witnesses all the lower bounds. The constants are absolute.

\end{statementblock}

Taking \(q=2\), the infimum of exponents \(\alpha\) with \(\Upsilon(G)=O(|G|^\alpha)\) for all finite groups is zero, and the infimum is not attained. This answers the asymptotic question of \href{https://arxiv.org/pdf/2506.04425\#page=43}{Blum-Smith, Derksen, Mixon, Qaddura and Vose, Section 4.2}. Cyclic groups alone witness the worst order. The lower bound concerns the worst representation of the specified group. The separate conjecture in the same section asks whether a finite-dimensional target can attain the exact infimum for each quotient. Our finite-dimensional bounds leave that open.

\href{https://hexagonmath.org/pdf/2612.01888v1\#page=83}{Ganz, Theorem 17.1} proves the upper bound of order \(\sqrt{\log(2|G|)}\) for Hilbertian metrics when \(d(x,gx)\) is independent of \(x\) for each \(g\). His proof allocates scales using the growth of displacement balls and compares Gaussian kernels across gaps in those scales. We use both ideas. Here even the number of points in an orbit may depend on \(x\). We let each atom choose its own scales and compare the resulting observations in a common space.

Here is a limitation of a direct extension of the translation proof. Reflect the plane across the horizontal axis. Use unit vectors with kernel \(e^{-t\|x-y\|^2}\), average them over each orbit and normalize the average, as in \href{https://hexagonmath.org/pdf/2612.01888v1\#page=84}{Ganz, Section 17.2}. The square root of any fixed nonnegative mixture of these squared distances over \(t>0\) cannot be bi-Lipschitz on this quotient. Indeed, along the fixed axis the squared distance to zero at displacement \(h\) is \(2(1-e^{-th^2})\). Lipschitz continuity and Fatou\textquotesingle s lemma force the mixing measure to have finite first moment. Along the perpendicular axis the normalized inner product with the vector at zero is

\[   \frac{e^{-th^2}}{\sqrt{(1+e^{-4th^2})/2}}
               =\frac1{\sqrt{\cosh(2th^2)}}.\]

The squared distance divided by \(h^2\) tends to zero for each \(t\) and is bounded by \(2t\), since normalization only increases this inner product. Dominated convergence rules out a lower Lipschitz bound. This tests just the fixed mixture. The quotient itself is a Euclidean half-plane.

There is also a monotonicity principle. If \(H\) is a subgroup of \(K\) and \(G\) a quotient of \(H\), then \(\Upsilon(G)\le\Upsilon(K)\). Thus no simple subquotient can have larger Euclidean contortion, answering a second question in the same section. We prove this by inducing a representation. We also allow overlapping supports. A set of atoms with too little nearby mass on the other side can take the place of a gap between supports.

Now identify points in \(\mathbb R^n\) differing by a vector of a full lattice \(\Lambda\). This gives a flat torus. We prove that its worst \(L_q\) distortion over lattices has order \(\sqrt{1+n/q}\). A finite subgroup of size \(\exp(O(n))\) in one torus witnesses this order simultaneously for every finite \(q\), and no smaller exponential order suffices. This addresses the Euclidean case of \href{https://hexagonmath.org/pdf/2612.01888v1\#page=96}{the question on growing target exponents in Ganz, Chapter 19}.

Both kinds of symmetry can occur at once. Take a product of the torus and an arbitrary Euclidean space, then quotient by a finite isometry group with orbits of size at most \(m\). The sharp worst distortion over these products has order \(\sqrt{1+(n+\log m)/q}\). The proof counts nearby lifts of a random representative. At large scales it discards whole lattice directions. The sum of the costs of these changing projections is controlled by counting the points that coalesce at each projection.

There is another way to measure the cost of symmetry. Fix the ambient dimension \(d\) and allow the group to grow without bound. For closed abelian actions, even with translations coupled to irrational rotations, the worst order is \(\sqrt{1+d/q}\). The useful scales are determined by the lengths of order-two points on a family of tori. The maps themselves live in a common space so that nearby tori can be compared. For a general discrete action there is a normal abelian subgroup of index \(m\le\exp(Cd\log(2d))\). Using the abelian and finite bounds in succession would multiply the two distortions. Observing both choices at once gives \(O(\sqrt{1+(d+\log m)/q})\) when the subgroup acts by translations on the invariant core and rotations on its orthogonal complement.

There can be many choices overall, but only exponentially many in \(d\) can be distinguished at any one scale inside a ball of comparable radius. For \(q\ge2\) this reduces the loss over the abelian bound to a factor \(O((\log(ed))^{1/q})\). The argument also allows continuous symmetries whenever the identity component of the closed group is solvable.

The Hilbert target dimension can be taken polynomial in \(d\). The difficulty is that one observation may have to detect shifts arbitrarily small compared with its noise level. To retain these shifts we approximate its derivatives as well as its values.

For the orbifold upper bound, the proofs on clouds in Sections 2-4 lead to the lattice estimates in Sections 7-8. Section 9 introduces a family of tori that changes with the point. Sections 11-13 combine the continuous and finite choices, and Section 14 reduces dimension. The lower bounds in Sections 5 and 10 and the transport application in Section 6 can be read separately.

For background on contortion and the translation case see
\cite{orbit,ganz}. The lower bound combines Fourier analysis
on a product of cycles, as in the binary case~\cite{kn}, with
a choice of characters adapted to the group. We use a subgroup
theorem of Sabatini~\cite{sabatini} to obtain a weaker estimate
for all finite groups. On tori we use the grouped projections
of Ganz~\cite{ganz} and the covering theorem of Letwin,
Reis and Rothvoss~\cite{lrr}. Earlier work of Agarwal,
Regev and Tang~\cite{art} uses compressed projections.
The estimate here sums the changes in local mass under
the actual orthogonal projections. For flat orbifolds we
use the structure theorem in Schmidt and Steinbach~\cite{ss}
and the index bound of Collins~\cite{collins}. For the passage from
complete orbifolds to global quotients we use
Cooper, Hodgson and Kerckhoff~\cite[Theorem~2.26]{chk}.

\section{A theorem about clouds}\label{sec:1}

By a cloud we mean a finitely supported probability measure \(\mu\) on a real Hilbert space. Its entropy is \(H(\mu)=\sum_x\mu(x)\log(1/\mu(x))\), summed over its atoms. Suppose every two clouds \(\mu,\nu\) in a family admit a coupling with

\[ \|x-y\|=\delta(\mu,\nu)
   :=\min_{z\in\operatorname{supp}\mu,\,w\in\operatorname{supp}\nu}
                   \|z-w\|
 \quad\text{almost surely}.                                  \tag{1}\]

Thus \(\delta\) agrees with every Wasserstein distance of order at least one on this family. In particular it is a metric. The triangle inequality also follows by gluing two couplings over their common marginal.

\begin{statementblock}{Theorem}{cloud}{Minimum distance couplings}

Fix \(1\le q<\infty\), \(0<\theta\le1\) and \(K\ge0\) for the whole family and assume (1). For each distinct pair write \(\delta\) for its distance. Suppose some shortest coupling puts mass at least \(\theta>0\) on pairs satisfying

\[ \min\{\mu(B(x,\delta/256)),\nu(B(y,\delta/256))\}\ge e^{-K},
 \quad K\ge0.                                                \tag{2}\]

Then the family with distance \(\delta\) satisfies

\[ c_q\le C\theta^{-1/\max(2,q)}\sqrt{1+K/q}.                    \tag{3}\]

The constant is absolute.

\end{statementblock}

In particular, if every cloud has entropy at most \(H\), we can take \(K=4H\) and \(\theta=1/2\). For \(H>0\) Markov\textquotesingle s inequality bounds the mass of atoms of size below \(e^{-4H}\) by \(1/4\) on each side. For \(H=0\) all clouds are point masses. Also, if \(m\) atoms in each cloud carry mass at least \(7/8\), take \(K=\log(8m)\) and \(\theta=1/2\) regardless of the remaining entropy. For uniform orbit measures take \(K=\log m\) and \(\theta=1\).

The gain in \(q\) comes from taking the \(q\)th root of a Gaussian density. It moves at speed of order \(1/(\sigma\sqrt q)\) when the mean moves at unit speed. To detect a small shift at this same rate one must look out into the tail. A test at the median would lose a factor \(\sqrt q\). Events of probability \(e^{-O(q)}\) still have indicators of constant \(L_q\) norm. We can afford the same exponential factor in the number of scales, so we make the mass quantiles correspondingly finer.

To deduce the upper bound in the orbit theorem, take a noncontracting \(D\)-Lipschitz map \(f\) of \(X\) into Hilbert space. Replace it by

\[       x\longmapsto |G|^{-1/2}(f(gx))_{g\in G}.\]

This standard symmetrization preserves both bounds and makes the action orthogonal by permuting coordinates, as in \href{https://arxiv.org/pdf/2506.04425\#page=12}{Blum-Smith et al., Theorem 7}. The minimum over representatives changes by a factor in \([1,D]\). Put uniform measure on each image orbit. Applying a common uniform group element to a nearest pair gives (1), and each atom has mass at least \(1/m\). Apply the cloud theorem and take the infimum over \(D\).

\subsection{The observation}\label{the-observation}

In the finite-dimensional span of finitely many clouds, at scale \(R\) perturb a random atom by a centered Gaussian with covariance \(\sigma^2 I\). We use the positive \(q\)th root of the resulting density as an \(L_q\) vector. For densities \(P,P'\) of equal or unequal mass write \(h(P,P')=\|\sqrt P-\sqrt{P'}\|_2\). If \(N_x\) denotes the Gaussian density with mean \(x\) and this covariance, then

\[ h(N_x,N_y)^2=2-2\exp(-\|x-y\|^2/(8\sigma^2)).\]

A wide gap in the useful scales presents a difficulty. Suppose two clouds consist of pairs of tight clusters, one near each end of a long segment. Inside each cluster the two clouds may differ by far less than the noise level. We must detect this small shift without spending energy at every intervening scale. We will identify the cluster first and test the shift in one direction inside that cluster.

\section{How each atom chooses its scales}\label{sec:2}

A marked cloud is a pair \(a=(\mu,x)\) with \(\mu(x)>0\). Give such pairs distance \(d_*(a,b)=\max\{\delta(\mu,\nu),\|x-y\|\}\) for \(b=(\nu,y)\). Put \(m_a(r)=\mu(B(x,r))\) with closed balls. For \(0<u\le1\) let \(r_a(u)\) be the least radius capturing mass \(u\). It is \(2\)-Lipschitz in \(a\) since (1) moves each coupled atom by at most \(d_*(a,b)\) and the center moves by at most as much.

First work with a finite family of finite clouds. We give the construction for \(q\ge2\). For \(q<2\) use the \(q=2\) estimate and embed Hilbert space isometrically into \(L_q\) by normalized Gaussian linear functionals.

Choose a large absolute \(A\), then a sufficiently large absolute \(B\). Let \(\epsilon=e^{-Aq}\) and \(\tau=e^{-K}\). Use the levels \(u=(1+\epsilon)^{-k}>\tau\) for integers \(k\ge0\). At a dyadic scale \(R\) a mark is active if \(m_a(R/128)\ge\tau\) and some level has

\[                 R/64\le r_a(u)\le 2^{17}R.\]

Choose noise according to local growth. Let \(Q_R(a)\) be the least dyadic power at least

\[ 1+\sum_{l\ge0}2^{-l}\log
        \frac{m_a(2^{l+8}R)}{m_a(R/128)}.                     \tag{4}\]

For each dyadic \(Q\ge1\) let \(A_{R,Q}\) consist of active marks with \(Q_R(a)=Q\). Use the weight

\[       w_{R,Q}(a)=(1-4096\,d_*(a,A_{R,Q})/R)_+\]

with zero for an empty set. A weight is one for a chosen observation and decays continuously as the marked cloud changes.

In each coordinate set

\[ \sigma=\frac{R}{B\sqrt{Q+q}},\qquad
 P_\mu=\int w_{R,Q}(\mu,x)^q N_x\,d\mu(x).\]

Use \(R P_\mu^{1/q}\), taking the \(L_q\) sum over coordinates, together with the barycenter in a Hilbert space embedded isometrically in \(L_q\). Subtract the value at one fixed cloud in every coordinate.

For every mark we have

\[ \max_{w>0} Q\le C(1+K),\qquad
 \sum_{R,Q:\,w>0}Q\le C e^{Aq}(1+K),                          \tag{5}\]

with maximum zero for the empty set. The first bound follows from the activity threshold. At most \(1+2Ke^{Aq}\) quantile levels occur. For a positive weight some such radius at the mark lies between \(R/128\) and \(2^{18}R\), by the Lipschitz bound on radii. Each radius therefore accounts for only a bounded number of scales. To sum the dyadic \(Q\) at one scale, pay twice their maximum. To sum those maxima over scales, telescope (4) with each ball mass replaced by \(\max(\tau,m_a)\) throughout. Indeed the denominator at the nearby active mark is at least both \(\tau\) and \(m_a(R/256)\), and its numerator is at most \(m_a(2^{l+9}R)\). Thus the sum of the logarithmic increments at fixed \(l\) is bounded by \((l+17)K\). The baseline ones and rounding cost at most twice the number of relevant scales in addition to a constant times the weighted sum of increments. This proves (5).

The derivative of \(N_x^{1/q}\) along a unit direction has \(L_q\) norm \((\mathbb E|Z|^q)^{1/q}/(q\sigma)\le C/(\sqrt q\,\sigma)\) for standard normal \(Z\). For coupled marks the triangle inequality and the weight bound therefore cost at most \(C_B\delta\sqrt{1+Q/q}\) after the factor \(R\), and zero if both weights vanish. Taking the pointwise \(L_q\) norm in the coupling variable contracts differences. For each mark with at least one positive weight,

\[ \sum_{R,Q:\,w>0}(1+Q/q)^{q/2}
 \le 2^{q/2}\left(1+q^{-q/2}(\max_{w>0}Q)^{q/2-1}\right)
             \sum_{R,Q:\,w>0} Q
 \le C_A^q(1+K/q)^{q/2},\]

where the last inequality uses \(1+K\le q(1+K/q)\) and \(q\le2^q\). Integrating over both endpoints gives the required Lipschitz bound.

\section{Recovering the distance}\label{sec:3}

We use two estimates at fixed \(R,Q\), suppressing these indices.

\textbf{Packing and noise.} In either cloud, a set of positive-weight atoms at mutual distances at least \(R/16\) has at most \(\exp(C2^l Q)\) points in any ball of radius \(2^{l+2}R\), \(l\ge0\). Indeed at each such mark \(a\), proximity to \(A_{R,Q}\) and (4) give

\[      m_a(2^{l+4}R)\le e^{2^l Q}m_a(R/64).\]

The large ball contains all the small balls under consideration. The small balls are disjoint, proving the count. Apply the estimate separately to the two clouds when using both.

If the correct center is within \(d/2\) of a mean and a competitor is at distance \(d\), the probability that the competitor is closer to a noisy observation is at most \(\exp(-d^2/(32\sigma^2))\). The separating hyperplane is at distance at least \(d/4\) from the mean. Thus, for competitors as above at distance at least \(R/8\), with the correct center within half that distance, the error probability is at most \(C e^{-c B^2(Q+q)}\). Indeed group distances from \(R/8\) upwards in doubling intervals. The exponent from the count grows as \(2^lQ\), while the negative exponent grows as \(B^2 4^l(Q+q)\).

\textbf{Tests.} If \(|\phi|\le1\) vanishes outside \(E\), then

\[ \left|\int\phi(P-P')\right|
 \le h(P,P')\sqrt{2(P(E)+P'(E))}.                            \tag{6}\]

Factor the difference of squares and apply Cauchy-Schwarz.

\subsection{Choosing a scale}\label{choosing-a-scale}

Use the pairs in (2), orienting towards the endpoint of smaller mass in the ball of radius \(t=\delta/64\). After an exchange of sides, mass at least \(\theta/2\) has its chosen endpoint \(x\) in \(\mu\). Put \(b=\mu(B(x,t))\le\nu(B(y,t))\). If \(b\ge1-\epsilon\), the two balls contain both ends of at least \(1-2\epsilon\) of the coupling. Project coupled differences onto \((x-y)/\delta\). Their projections are at least \(\delta-2t\) on this event and at least \(-\delta\) elsewhere, so the barycenters suffice.

Otherwise take the first level above \(b\). Its radius \(r\) exceeds \(t\), and by choice of the level

\[ \mu(B(x,s))\le (1+\epsilon)b\qquad(0\le s<r).                \tag{7}\]

We distinguish two cases. Take the largest dyadic \(R\) at most \(\delta\) for \(r\le2^{15}\delta\), and at most \(r\) otherwise. In both cases \(R/128\ge\delta/256\) so the mark has weight one at the chosen coordinate. One case receives mass at least \(\theta/4\).

\subsection{A nearby scale}\label{a-nearby-scale}

For \(r\le2^{15}\delta\), at the common \(R\), for each \(Q\) take maximal \(R/16\)-separated sets of positive-weight atoms separately on both sides. Assign an observation to the side of its nearest center. Under any component the correct side has a center within \(R/16\), and all centers on the other side are at least \(\delta\ge R\) away by (1). If a set is empty its side is never chosen. The nearest-center test has error at most \(Ce^{-cB^2(Q+q)}\) under each positive component. Use the decision region of whichever side has larger total weighted mass \(M\) in that coordinate. The two masses of this region are at least \((1-e^{-Aq})M\) on that side and at most \(e^{-Aq}M\) on the other. The distance of the roots in \(L_q\) is at least the difference of the roots of these masses, hence at least \(c M^{1/q}\). Summing \(q\)th powers over \(Q\) gives the claim since the sum of the \(M\) is at least \(\theta/4\).

\subsection{Detecting a shift across a gap}\label{detecting-a-shift-across-a-gap}

Suppose instead that the second case has mass at least \(\theta/4\). Now \(R>2^{14}\delta\) may depend on the pair of atoms. Fix \(R,Q\) and consider the pairs assigned this coordinate. Choose a maximal \(R/3\)-separated set of their first endpoints \(x_i\), keeping one partner \(y_i\) for each. Write \(b_i=\mu(B(x_i,t))\). By (7) each \(B(x_i,R/3)\) has mass at most \((1+\epsilon)b_i\). Thus the total mass assigned this coordinate is at most \((1+\epsilon)\sum_i b_i\).

Assign observations to their nearest center using all \(x_i\) together with a maximal \(R/16\)-separated set of positive-weight atoms of either cloud outside the union of the balls \(B(x_i,R/4)\). Break ties in a fixed order. Write \(E_i\) for the cell of \(x_i\). For later use we record two consequences.

\begin{itemize}
\tightlist
\item
  Good pairs have \(x'\in B(x_i,t)\) and \(y'\in B(y_i,t)\). They have mass at least \((1-\epsilon)b_i\) in the full coupling. Indeed the second ball has mass at least \(b_i\), and each of its partners is in \(B(x_i,R/3)\) by (1). By (7) at most \(\epsilon b_i\) of that mass can miss the first ball. For both means on a good pair, misclassification has probability at most \(Ce^{-cB^2(Q+q)}\) by packing.
\item
  For \(d=\|x'-x_i\|>R/3\), each positive-weight mean has another center within \(R/4\), either another selected center or a point of the added net. Its distance from \(x_i\) is at least \(d-\delta\). The bisector margin is at least \((d-\delta-R/4)/2>d/10\), so its probability of \(E_i\) is at most \(C\exp(-c d^2/\sigma^2)\).
\end{itemize}

Set

\[ \eta=\delta/\sigma,\quad u=\min(q,\eta\sqrt q),\quad
 v_i=(x_i-y_i)/\delta,\quad G_q=\Pr[Z\ge2\sqrt q]\ge e^{-4q}.\]

The last bound follows by integrating on an interval of length \(1/(2\sqrt q)\) to the right of the threshold. Our test set is

\[ L_i=\{z:\langle z-x_i,v_i\rangle\ge2\sigma\sqrt q-\delta/16\},
 \quad D_i=E_i\cap L_i.\]

We claim

\[ P_\mu(D_i)\ge \tfrac12 b_i e^{-u/16}G_q,\qquad
 P_\mu(D_i)\ge e^{u/4}P_\nu(D_i).                             \tag{8}\]

The multiplicative comparison is important for shifts arbitrarily small relative to the noise.

For a coupled pair \((x',y')\) write \(P=w(\mu,x')^qN_{x'}\) and \(P'=w(\nu,y')^qN_{y'}\). For any event \(D\), inequality (6) gives

\[ |P(D)-e^{u/4}P'(D)|
 \le C e^{u/4}\min(1,u)\sqrt{P(D)+P'(D)} .                    \tag{9}\]

Indeed the ordinary square-root distance is bounded by \(\min(2,2048q\delta/R+\eta/2)\le C\min(1,u)\), using the derivative of \(w^{q/2}\). The extra term \((e^{u/4}-1)P'(D)\) fits the same bound.

On good pairs \(x'\in B(x_i,t)\) and \(y'\in B(y_i,t)\), of mass at least \((1-\epsilon)b_i\), the first weight satisfies

\[ w(\mu,x')^q\ge (1-64\delta/R)^q\ge e^{-128q\delta/R}\ge e^{-u/16}.\]

For the last inequality use \(B\ge4096\) and \(\delta/R<2^{-14}\). Before restricting to \(E_i\), the first Gaussian has probability at least \(G_q\) of \(L_i\), while the second has probability at most

\[ \Pr[Z\ge2\sqrt q+(59/64)\eta]\le G_q e^{-\eta\sqrt q}
 \le G_q e^{-u}.\]

This follows by translating the Gaussian density in the tail integral. Thus \(P(L_i)-e^{u/4}P'(L_i)\) is at least \(c e^{-u/16}G_q\min(1,u)\). Both means are classified in \(E_i\) except with probability \(Ce^{-c B^2(Q+q)}\). This alone gives the first assertion of (8). For the second apply (9) to \(L_i\setminus E_i\), preserving the factor \(\min(1,u)\).

Other pairs with \(x'\in B(x_i,R/3)\) have mass at most \(2\epsilon b_i\) by (7). Apply (9) directly on \(D_i\). For \(2^lR/3<\|x'-x_i\|\le2^{l+1}R/3\), \(l\ge0\), their mass by (4) and (7) is at most \((1+\epsilon)b_i e^{2^l Q}\) and each positive component assigns \(E_i\) probability at most \(C e^{-cB^2 4^l(Q+q)}\), by the margin estimate. Consequently the total error in the multiplicative comparison, including the cell restriction on good pairs, is bounded by

\[ C b_i e^{u/4}\min(1,u)(e^{-Aq}+e^{-c'B^2(Q+q)}).\]

Since \(u\le q\) and \(G_q\ge e^{-4q}\), first choosing \(A\) large and then \(B\) large proves (8).

Taking \(q\)th roots in (8) now gives

\[ R\|(P_\mu^{1/q}-P_\nu^{1/q})1_{D_i}\|_q
 \ge c R b_i^{1/q}(1-e^{-u/(4q)})\ge c'\delta b_i^{1/q}.\]

Indeed \(u/q=\min(1,\eta/\sqrt q)\ge\delta/R\). The \(D_i\) are disjoint at each coordinate and the mass assigned there is at most \((1+\epsilon)\sum_i b_i\). Sum \(q\)th powers over all cells and coordinates. This proves (3).

\subsection{Infinite families and measures with tails}\label{infinite-families-and-measures-with-tails}

The same construction works for Radon probability measures on an arbitrary real Hilbert space whenever each distinct pair admits a coupling at its minimum support distance and satisfies (2). Here are the details needed to interpret the map. Use all support points as marks. Each Radon measure is concentrated on a separable closed subspace, so gluing and all pairwise tests can be performed in a separable space. For each measure, ball masses at fixed radii and hence the quantile radii are Borel functions of the center. The weights are continuous in the marked metric. If the level one has infinite radius, discard it at that mark. A bounded-distance coupling preserves finiteness of the radius at each level. In the pair selection \(b<1-\epsilon\) ensures the next level is below one. Every positive weight implies \(m_a(R/64)\ge\tau\) by proximity to an active mark, so all the separated nets used above are finite.

Fix a reference measure \(\mu_0\). Use the integral of \(x-y\) under a shortest coupling of \(\mu,\mu_0\) for the relative barycenter. This integral exists even without moments. Project both coordinates onto the ball about zero of radius \(j\). The difference is bounded by \(\delta(\mu,\mu_0)\) and tends to \(x-y\). Thus the relative barycenter is the limit of differences of ordinary truncated means, independent of the coupling. Differences between any two relative barycenters are the corresponding integrals for that pair by the same argument.

For Gaussian observations take a linear Gaussian process \(W(v)\) with covariance \(\mathbb E W(v)W(w)=\langle v,w\rangle\), obtained from independent standard normals on an orthonormal basis. Use densities

\[       N_x=\exp(W(x)/\sigma-\|x\|^2/(2\sigma^2))\]

against the process law. On every finite set of directions the observations \(\sigma W(v)\) have exactly the required shifted normal law by completing the square. In particular the nearest-center test minimizes \(\|v\|^2-2\sigma W(v)\) over its finite set of centers \(v\). The tests and the derivative estimates use only finitely many directions at once. The density depends continuously on \(x\) in \(L_1\) by the square-root distance formula, so the mixtures exist as integrals in \(L_1\). The mixture inequality follows first for simple functions and then by approximation, since \(\|P^{1/q}-{P'}^{1/q}\|_q^q\le\|P-P'\|_1\). Estimate (5) ensures the anchored map is defined in the countable \(L_q\) sum. This also handles infinite families of finite clouds.

\section{Sharp contortion for every finite abelian group}\label{sec:4}

\begin{statementblock}{Theorem}{abelian}{Prescribing the group}

For every finite abelian group \(G\) of order \(N\),

\[ \Upsilon_q(G)\asymp \sqrt{1+(\log N)/q} \quad (1\le q<\infty)\]

with absolute constants. A finite subset of the quotient of a faithful representation of real dimension \(O(\log(2N))\) witnesses the lower bound for all \(q\).

\end{statementblock}

The upper bound follows by applying the cloud theorem to uniform orbit measures, each of entropy at most \(\log N\). For the lower bound, the issue is whether the group can be prescribed. The binary code quotients of \href{https://arxiv.org/pdf/math/0510547\#page=8}{Khot and Naor, Section 3} give the Fourier obstruction for elementary abelian \(2\)-groups. \href{https://hexagonmath.org/pdf/2612.01888v1\#page=83}{Sharp Hilbert distortion of flat tori and their finite subgroups, Theorem 17.1} proves the upper bound for Clifford translations with sharp examples along a sequence. Its \href{https://hexagonmath.org/pdf/2612.01888v1\#page=90}{Chapter 18} counts short dual words by order for powers of a cycle.

Here different primes can contribute very different numbers of cyclic factors. Multiplying all frequencies by a small integer can annihilate most of the character group, making short invariant frequencies easy to find. We choose a single prime \(p\) and test the embedding only on shifts of order dividing \(p\). Every short invariant frequency left by our construction is invisible to these shifts.

\subsection{Choosing the action}\label{choosing-the-action}

The trivial group is immediate. Take \(N\ge2\), let \(m\) be the exponent of \(G\) and write \(U_j\) for the complex \(j\)th roots of unity. Put

\[ r=\lceil32\log N\rceil,\quad c=10^{-4},\qquad
 \Omega=U_m^r\subset\mathbb C^r.\]

Choose independent uniform characters \(\chi_1,\ldots,\chi_r\) from \(A=\widehat G\). Let \(g\) act by multiplying coordinate \(i\) by \(\chi_i(g)\). This action preserves \(\Omega\) and is orthogonal on the underlying real space. Choose a prime \(p\mid m\) maximizing \(s=\dim_{\mathbb F_p} A/pA\). By the structure theorem for finite abelian groups, \(A\) has \(s\) generators and its \(p\)-primary subgroup has order at least \(2^s\).

Represent each frequency on \(\Omega\) by \(k\in\mathbb Z^r\) with \(-m/2<k_i\le m/2\). It is invariant exactly when \(\prod_i\chi_i^{k_i}=1\). We claim that the characters can be chosen faithfully so that

\[ k\ \text{invariant},\quad \|k\|_2^2\le cr
 \quad\Longrightarrow\quad k\in p\mathbb Z^r.\]

For nonzero \(k\) put \(a=\gcd(|k_1|,\ldots,|k_r|)\). In additive notation the map \(A^r\to A\) given by these coefficients has image \(aA\) by Bezout\textquotesingle s identity. Thus the probability of invariance is \(1/|aA|\). When \(p\nmid a\), multiplication by \(a\) preserves the entire \(p\)-primary subgroup. Also \(|A/aA|\le a^s\) since \(A\) has \(s\) generators. Hence

\[ \log N\le \log|aA|+s\log a
 \le \log|aA|\log_2(2a),\qquad
 \log|aA|\ge \frac{r}{68a},\]

using \(r\le34\log N\) and \(\log_2(2a)\le2a\).

For a given \(a\), the vector \(z=k/a\) has integer entries and \(\|z\|_1\le\|z\|_2^2\le cr/a^2\). Weighting each possible vector by \(\exp(8cr/a-8a\|z\|_1)\ge1\) bounds their number by

\[ e^{8cr/a}\left(\frac{1+e^{-8a}}{1-e^{-8a}}\right)^r
 \le \exp\left(\frac{(8c+3e^{-8})r}{a}\right)
 \le e^{r/(136a)}.\]

Here \(ae^{-8a}\le e^{-8}\) for \(a\ge1\). Summing the failure probabilities over \(a\le u=\sqrt{cr}\) with \(p\nmid a\) gives at most \(u\exp(-u/(136c))\le136c/e<1/4\). Each nonidentity \(g\) is killed by all characters with probability at most \(2^{-r}\) since characters separate points. The chance of any such \(g\) is at most \(N2^{-r}<1/4\). This proves the claim.

\subsection{A shift that detects distortion}\label{a-shift-that-detects-distortion}

For \(X\in\Omega\), uniform \(T\in U_p^r\) and any fixed \(g\) the squared distance \(\|XT-gX\|_2^2=\sum_i |T_i-\chi_i(g)|^2\) is a sum of independent variables in \([0,4]\), each of mean two. By Hoeffding\textquotesingle s inequality the chance it is below \(r\) is at most \(e^{-r/8}\). Since \(Ne^{-r/8}<1\), some fixed \(T\) gives orbit distance at least \(\sqrt r\) for every \(X\).

A spectral comparison at fixed gap can cost order \(q\), as in \href{https://hexagonmath.org/pdf/2612.01888v1\#page=53}{Ganz, Lemma 11.5}. We first erase the frequencies invisible to the shift. On the rest we run a walk for time proportional to \(q\) before interpolation. Its displacement costs only \(\sqrt q\).

Write \(J\) for averaging over all shifts in \(U_p^r\). This projects onto the \(p\)-divisible frequencies. Work on \(\Omega/G\) with the image of uniform measure, equivalently on invariant functions on \(\Omega\).

For \(a\ge1\) take independent continuous-time simple random walks on the \(m\)-cycles starting at one, each with a Poisson number of steps of mean \(\lambda=L a m^2/r\), where \(L\) is a large absolute constant. Let \(Y\) be the vector of endpoints and set \(Pf(X)=\mathbb E_Y f(XY)\). Its multiplier is

\[ \exp\left(-\lambda\sum_i(1-\cos(2\pi k_i/m))\right).\]

For the centered frequency representatives the sum is at least \(8\|k\|_2^2/m^2\). Thus \(\|P(I-J)\|_{2\to2}\le e^{-8Lca}\). The squared step cost \(S=\|Y-1\|_2^2\) is a sum of independent terms in \([0,4]\) with total expectation

\[ 2r(1-e^{-\lambda(1-\cos(2\pi/m))})\le4\pi^2 La.\]

In particular \((\mathbb E S^{a/2})^{1/a}\le C_L\sqrt a\). Indeed \(\mathbb E e^{S/4}\le\exp((e-1)\mathbb E S/4)\) by convexity on each summand, and \(s^{a/2}\le(2a/e)^{a/2} e^{s/4}\).

Let \(F\) be the lift of an embedding into \(L_q\) with Lipschitz constant one and distortion \(D\). For \(q\ge2\) use \(a=q\). Interpolating by the Riesz-Thorin theorem between the \(L_2\) estimate for \(P(I-J)\) and its \(L_\infty\) norm at most two gives \(L_q\) norm at most \(2e^{-16Lc}\le1/2\). The same bound holds on \(L_q\)-valued functions by integration over target coordinates. As \((I-J)^2=I-J\) and \(P\) commutes with \(J\),

\[ \|(I-J)F\|_{L_q}
 \le 2\|F-PF\|_{L_q}+\tfrac12\|(I-J)F\|_{L_q}.\]

All norms integrate over the uniform point and the target. The first difference is bounded by the \(q\)th moment norm of \(\sqrt S\) by Jensen. Since \(JF\) is invariant under \(T\),

\[ \sqrt r/D\le\|F(\cdot T)-F\|_{L_q}
 \le2\|(I-J)F\|_{L_q}\le C\sqrt q.\]

For \(1\le q<2\) use \(a=2\). There is a Hilbert map \(f\) satisfying \(\|f(x)-f(y)\|^2=\|F(x)-F(y)\|_q^q\). Indeed one may send each scalar value \(v\) to \(e^{itv}-1\) in the space with squared norm given by integrating against \(|t|^{-1-q}\,dt\), normalize using the pair \(0,1\), and integrate over target coordinates. Apply the preceding \(L_2\) argument to \(f\), keeping the step estimate in the form

\[ (\sqrt r/D)^q\le\mathbb E_X\|f(XT)-f(X)\|^2
 \le C\mathbb E_{X,Y}\|f(XY)-f(X)\|^2
 \le C\mathbb E S^{q/2}\le C'.\]

Together with \(D\ge1\) this gives the lower bound uniformly.

\subsection{Passing to subquotients}\label{passing-to-subquotients}

Suppose \(H\le K\) and \(H\) maps onto \(G\). Then \(\Upsilon(G)\le\Upsilon(K)\). Take a finite set of orbits in any orthogonal representation of \(G\), with representatives of norm at most \(R\). Let \(H\) act through \(G\). Append the constant \(R\) as a trivial coordinate and induce to \(K\). There is one orthogonal copy per left coset of \(H\). Place the points in the identity copy. An element outside \(H\) moves that copy to an orthogonal one. The squared distance from a padded \(x\) to such a translate of a padded \(y\) is

\[ \|x\|^2+\|y\|^2+2R^2\ge(\|x\|+\|y\|)^2.\]

Thus the quotient preserves all the chosen distances. To pass from finite sets to the whole metric for Hilbert targets, anchor one point at zero. Each candidate inner product lies in a compact interval by the upper distance bounds to the anchor. Positive semidefiniteness and both distance inequalities are closed constraints on finite submatrices. Compactness gives a simultaneous Gram matrix and hence a Hilbert realization.

In particular, if \(G\) is abelian of order \(N\), its finite witness transfers directly, so \(\Upsilon_q(K)\gtrsim\sqrt{1+(\log N)/q}\) for every \(q\). A nontrivial solvable group \(K\) of derived length \(d\) has some derived factor of order at least \(|K|^{1/d}\) and hence contortion at least a constant times \(\sqrt{(\log |K|)/d}\).

There is a consequence for \textbf{every} finite group. For \(M=|K|\ge3\), \href{https://arxiv.org/pdf/2107.13506\#page=1}{Sabatini, Theorem 1} gives a subgroup of nilpotency class at most two and order at least \(M^{1/(32\log_2\log_2 M)}\). Its derived subgroup is central, so at least one of the derived subgroup and the abelianization has order at least \(M^{1/(64\log_2\log_2 M)}\). Thus

\[ \sqrt{\frac{\log M}{\log_2\log_2 M}}
 \ \lesssim\ \Upsilon(K)\ \lesssim\ \sqrt{\log M}.\]

These estimates leave open whether the iterated logarithm is necessary.

\section{Transport with overlapping supports}\label{sec:5}

Can the cost of moving mass alone force the full distortion even when all supports coincide? For such measures the minimum distance between supports is zero. The cloud theorem does not even define the desired metric.

For finite laws write \(\delta=W_\infty(\mu,\nu)\), the minimum over couplings of the largest displacement. Put \(a=\max(2,q)\). Let \(U_s\) denote the open \(s\)-neighborhood of a set \(U\).

\begin{statementblock}{Theorem}{transport}{Bottleneck transport}

Suppose each law on a real Hilbert space uses at most \(m\) atoms. For every distinct pair, in some order, suppose there is a set \(U\) of atoms with

\[ b=\mu(U)\ge e^{-3a},\qquad
 \nu(U_{\delta/4})\le e^{-a/32} b .                          \tag{10}\]

Then the \(L_q\) distortion for \(W_\infty\) is at most \(C\sqrt{1+(\log m)/q}\). For each \(q\) this order is sharp even if all measures are positive on the same \(m\) points.

\end{statementblock}

At \(q=2\) it suffices that every coupling moves at least \(1/8\) of the mass by at least \(\delta/4\). Indeed the maximum mass that can be matched at distances strictly below \(\delta/4\) equals \(1-\max_U(\mu(U)-\nu(U_{\delta/4}))\) by max-flow min-cut. A maximizing set satisfies (10). Consequently, on such families the same sharp order holds for embedding any Wasserstein distance \(W_p\), \(1\le p\le\infty\), into Hilbert space, since \(\delta/32\le W_1\le W_p\le\delta\). For all \(q\) the simpler condition that an eighth of one law lies at distance at least \(\delta/4\) from the other support suffices.

\subsection{A second observation}\label{a-second-observation}

Use the proof for target \(L_a\). Keep the marked metric with the new \(\delta\). Use a coupling moving each atom by at most \(\delta\). The quantile Lipschitz estimate, (4), (5) and the upper bound use only this upper limit on the displacements. Set \(\tau=e^{-16a}/m\) and \(K=\log(1/\tau)\). Widen the activity interval to \([R/512,2^{21}R]\). A positive weight still forces a comparable positive quantile radius since \(2/4096<1/512\). Choose \(B\) sufficiently large compared with all fixed numerical constants.

We need the total observed mass at a scale to be at most one. Besides the original observations, take a second copy with weights at each scale replaced by

\[     \beta_Q=\frac{w_{R,Q}}{\max(1,\|(w_{R,Q})_Q\|_a)} .\]

Radial truncation is \(2\)-Lipschitz in \(\ell_a\) by the triangle inequality. Thus the sum of the \(a\)th powers of the weight changes costs at most \(2^a\) times the earlier estimate. The cost of changing the Gaussian with the weights fixed can only decrease. This proves the upper bound for both copies.

Fix \(\mu,\nu\) as in (10). Discard from consideration atoms of individual mass below \(\tau\) on either side, a total coupling mass of at most \(2e^{-16a}\). As before, all observations still use the complete laws. Take \(t=\delta/512\). For each remaining atom let \(r\) be the radius of the first level strictly above the mass in its \(t\)-ball, with \(r=\infty\) if that mass is one. Call it near if \(r\le2^{19}\delta\) and isolated otherwise. At the largest dyadic \(R\le\delta\) each near atom has some weight one, so the second copy counts its full mass. Each isolated \(x\) in \(\mu\) satisfies

\[  \mu(B(x,8\delta)\setminus B(x,t))
                    \le\epsilon\mu(B(x,t)).                 \tag{11}\]

The same holds on the other side.

At this common scale the second copy can test any set \(V\) of near atoms on one side. In each \(Q\) use one maximal net in the union of the positive-weight atoms, with mutual distances greater than \(R/32\). Give each observation the label of its nearest center, retaining \(Q\) in the label. Under any contributing atom the label lies within \(R/16\) of that atom except with probability at most \(\xi=e^{-16a}\). Indeed a correct center is within \(R/32\), the packing proof still uses disjoint \(R/64\) balls, and we increase \(B\). Accept labels within \(R/16\) of \(V\). The accepted mass on the first side is at least \((1-\xi)\) times the mass of \(V\). On the other it is at most the mass within \(R/8\) of \(V\) plus \(\xi\). Here the normalization prevents charging any atom twice. The norm of the difference divided by \(R\) is at least the difference of the \(a\)th roots of these totals.

\subsection{The side on which to test}\label{the-side-on-which-to-test}

Choose maximal centers \(x_i\) among the isolated atoms of \(U\) at mutual distances greater than \(4\delta\). Write \(I\) for \(U\) inside the union of their closed \(t\)-balls. Let \(V\) consist of the retained atoms of \(U\) outside their closed \(4\delta\)-balls. All atoms of \(V\) are near. By (11)

\[             \mu(V)\ge b-\mu(I)-\epsilon-\xi .\]

Call a match from \(I\) long if its second endpoint lies outside \(U_{\delta/4}\).

If the long mass is below \(0.001b\), test \(V\). At least \(\mu(I)-0.001b\) of \(\nu\) lies in \(U_{\delta/4}\) but more than \(R/8\) from \(V\), since every partner of \(I\) is within \(\delta+t\) of a center. Hence the two totals \(P,P'\) satisfy

\[ P\ge b-\mu(I)-\epsilon-2\xi,\qquad
 P'\le e^{-a/32}b-\mu(I)+0.001b+\xi .\]

For \(2\le a\le100\) the difference exceeds \(0.05b\) and we can truncate \(P\) at \(b\) without losing this gap. The derivative of the root on this interval is at least \(b^{1/a-1}/a\). For \(a>100\), \(\mu(I)\le(e^{-a/32}+0.001)b\), so \(P\ge0.95b\) and \(P'\le e^{-a/32}b+\xi\). Here we bounded \(P'\) directly by (10), since the \(R/8\)-neighborhood of \(V\) lies in \(U_{\delta/4}\). Again the roots differ by an absolute constant.

In the remaining case keep the long matches with retained second endpoint \(y\). At least \(0.0004b\) has the same type of second endpoint. If that type is near, test the set of these \(y\) on the second side. Its closed \(R/8\)-neighborhood lies in the union of the annuli in (11), since \(y\) is within \(\delta+t\) of its center but at least \(\delta/4\) from all centers. This neighborhood has \(\mu\)-mass at most \(\epsilon\). Thus the accepted masses are at least \(0.0003b\) and at most \(\epsilon+\xi\), respectively. This proves the desired separation.

\subsection{Two isolated ends}\label{two-isolated-ends}

Otherwise pair each such \(y\) with its center \(x_i\), carrying the original matched mass. Their distance \(D\) is between \(\delta/4\) and \(\delta+t\). Use the endpoint of smaller \(t\)-ball mass. Exchange sides if necessary so at least \(0.0002b\) is oriented the same way. If both balls have mass at least \(1-\epsilon\), the barycenters are separated by at least \((1-2\epsilon)(D-2t)-2\epsilon\delta\).

For every other selected pair take the dyadic scale just below or equal to the radius \(r\) at the chosen endpoint. Then \(R>2^{18}\delta\). Use the original observations and the gap test with \(D\) in place of \(\delta\) in the direction, tail threshold, \(\eta\) and \(u\). Here are the details of the comparison. The chosen endpoint has weight one. Every original partner of a point in the opposite \(t\)-ball lies within \(D+t+\delta<R/3\) of it. Thus the same good mass estimate holds, with \(t\le D/128\). The distant-cell estimate still uses displacement at most \(\delta\). In (9) the bound for the square-root distance costs at most four times as much since \(\delta\le4D\). On good pairs \(4096t\le32D\), so the bound \(e^{-u/16}\) for the first weight to power \(a\) still holds. This proves (8) with unchanged exponents by enlarging \(A,B\).

The mass accounting also survives the replacement of first endpoints by centers. The original endpoints assigned to a selected cell lie within \(R/3+t<r\) of its anchor on the chosen side, so (7) still bounds their total mass. Summing over the cells therefore gives distance at least \(c\delta(0.0002b)^{1/a}\gtrsim\delta\).

\subsection{The same support throughout}\label{the-same-support-throughout}

Use the grid of the abelian construction with an elementary abelian group of order \(N=2^j\) and \(r=\lceil32\log N\rceil\). It has \(2^r\) points. Choose the largest \(j\) with \(2^r\le m\), so \(\log N\asymp\log m\) for sufficiently large \(m\). Pad to \(m\) points if necessary. Mix every orbit law with the same uniform background on all \(m\) points of weight \(e^{-10a}\). Matching the background identically gives bottleneck distance at most the original orbit distance. Taking \(U\) to be the original orbit forces at least \(1-2e^{-10a}\) of any coupling to move at least that far. Thus the bottleneck distance is unchanged and (10) holds. Every \(W_p\) is within a constant factor of it. This gives the lower bounds. For bounded \(m\) the unit lower bound suffices.

\section{Counting across projected lattices}\label{sec:6}

For a full lattice \(\Lambda\subset\mathbb R^n\) write \(T_\Lambda=\mathbb R^n/\Lambda\) with the distance induced by \(\delta_\Lambda(x)=\min_{\lambda\in\Lambda}\|x-\lambda\|_2\).

\begin{statementblock}{Theorem}{torus}{Euclidean flat tori}

Uniformly for \(n\ge1\) and \(1\le q<\infty\),

\[         \sup_{\Lambda\subset\mathbb R^n} c_q(T_\Lambda)
             \asymp \sqrt{1+n/q}.\]

For each \(n\) one finite subgroup of one torus witnesses the lower bound for all \(q\). We impose no dimension constraint on the target.

\end{statementblock}

We will prove the upper bound in the next section together with the bound for clouds on flat tori.

\href{https://hexagonmath.org/pdf/2612.01888v1\#page=5}{Ganz, Theorem 1.1 and Chapter 11} gives the sharp Hilbert order in \(O(n\log(2n))\) coordinates and simultaneous witnesses with a lower bound of order \(\sqrt n/q\) for the Euclidean ball. A Hilbert map works at every \(q\) by Gaussian linear functionals. To gain the factor \(\sqrt q\) at larger \(q\), we use the \(q\)th root of a Gaussian density reduced modulo a lattice. At each distance scale we first project away the part of the torus that is already too small to matter. The key count is that all the local packing costs together are \(O(n)\) even though the lattice changes from scale to scale.

\subsection{Which projection to use}\label{which-projection-to-use}

We recall the dyadically grouped filtration from \href{https://hexagonmath.org/pdf/2612.01888v1\#page=12}{Ganz, Lemmas 2.1 and 2.2 and (2.1)}. There are successive orthogonal projections onto nested spaces \(V_1=\mathbb R^n\supset V_2\supset\cdots\supset V_{s+1}=0\). Write \(P_j\) for projection onto \(V_j\), \(D_j=P_j\Lambda\) and \(N_j=D_j\cap(V_j\ominus V_{j+1})\). The \(D_j\) are full lattices in their spaces. There are scales \(r_{j+1}\ge2r_j>0\) such that, with \(k_j=\operatorname{rank}N_j\),

\[  \sum_j k_j=n,\quad \det N_j\ge r_j^{k_j},\qquad
                  \rho(N_j)\le C_0\sqrt{k_j}\,r_j.               \tag{12}\]

Here \(\rho\) is the Euclidean covering radius. For clarity, before grouping, take a nonzero sublattice of smallest determinant to the reciprocal of its rank, then project away its span and repeat. A minimizer exists by discreteness of exterior powers, and is primitive by saturation. Lifting any further sublattice and adjoining the minimizer shows that these scales are nondecreasing. A minimizing block divided by its scale has determinant one and every sublattice has determinant at least one. Its dual has the same property by duality between primitive sections and orthogonal quotients.

Group successive blocks whose scales are in \([r_j,2r_j)\) for dyadic \(r_j\). Determinants multiply along this filtration, so the first determinant bound holds. The dual of a grouped block has the reverse filtration with dual factors. Each rank-\(h\) sublattice of \(N_j^*\) therefore has determinant at least \((2r_j)^{-h}\). Indeed the determinant of any sublattice is at least the product of the determinants of its section and projection at each split, since further orthogonal projection cannot increase volume. Thus the dual of \(N_j/(2r_j)\) is weakly stable. Applying \href{https://arxiv.org/pdf/2610.29238\#page=4}{Letwin, Reis and Rothvoss, Theorem 1.2} with the Euclidean unit ball and \(\mathbb E\|Z\|_2\le\sqrt{k_j}\) for standard Gaussian \(Z\) gives (12). This is also \href{https://hexagonmath.org/pdf/2612.01888v1\#page=19}{Ganz, Corollary 3.3}.

Let \(\delta_j=\delta_{D_j}(P_jx)\). Lifting a nearest point from \(D_{j+1}\) and then correcting by \(N_j\) gives

\[  0\le\delta_j^2-\delta_{j+1}^2\le C_0^2 k_j r_j^2 .\]

Fix \(A\ge100\max(1,C_0)\) and put

\[       T_0=0,\quad T_j=A\Big(\sum_{i\le j} k_i r_i^2\Big)^{1/2}.\]

At a dyadic scale \(R\) use index \(j=j(R)\) with \(T_{j-1}\le R<T_j\), ignoring \(R\ge T_s\). If \(R\le\delta_\Lambda(x)<2R\), this index exists and \(0.99R\le\delta_j<2R\). Thus the discarded directions cannot hide the distance being tested.

Write \(\lambda_j\) for the shortest nonzero length of \(D_j\). Call a scale used for the lattice count if \(\lambda_j\le64R\). We will also use the inequality \(\lambda_j\le2\rho(N_j)<T_j\). Indeed the midpoint of a shortest nonzero vector of \(N_j\) is at distance half its length from \(N_j\).

\subsection{The total packing cost}\label{the-total-packing-cost}

Put \(F_j(u)=\log|D_j\cap B(0,u)|\), with \(F_{s+1}=0\). For each used \(R\) define

\[ Q_R=1+\sum_{l\ge0}2^{-l}
       \big(F_j(2^{l+8}R)-F_j(R/128)\big),\quad j=j(R).\]

We claim

\[                          \sum_{R\text{ used}} Q_R\le Cn.       \tag{13}\]

The baseline one is absorbed up to a constant by the \(l=0\) difference. Some multiple of a shortest vector has length between \(R\) and \(65R\). Translating the lattice points in \(B(0,R/128)\) by this vector gives a disjoint copy in \(B(0,256R)\).

For fixed \(l\), sum the differences over \textbf{all} dyadic \(R<T_s\), including skipped scales. Put \(b=2^{-7}\), \(c=2^{l+8}\) and \(\Delta_j=F_j-F_{j+1}\). Since \(F_{j(R)}=\sum_{j:R<T_j}\Delta_j\), shifting the two dyadic sums gives exactly

\[ \sum_{R<T_s}\big(F_{j(R)}(cR)-F_{j(R)}(bR)\big)
          = \sum_{j=1}^s\ \sum_{bT_j\le u<cT_j}\Delta_j(u),     \tag{14}\]

where \(u\) is dyadic. All sums for fixed \(l\) are finite after dropping zero terms at small radii. We need no sign assumption on \(\Delta_j\). Each fiber of the projection of \(D_j\cap B(0,u)\) into \(D_{j+1}\) has at most \(|N_j\cap B(0,2u)|\) points, by subtracting one of them. Placing disjoint Voronoi cells up to null boundaries around these points of \(N_j\) and using (12) yields

\[ \Delta_j(u)
 \le \log |N_j\cap B(0,2u)|
 \le k_j\log\left(C\left(1+\frac{u}{\sqrt{k_j}\,r_j}\right)\right).\]

Indeed the cells lie in the ball of radius \(2u+\rho(N_j)\) and the unit ball in dimension \(k\) has volume at most \((C/\sqrt k)^k\). For \(u<cT_j\) the right side is at most

\[ C k_j(1+l)+C\sum_{i<j}4^{i-j}k_i .\]

To see this, divide \(T_j^2\) by \(A^2 k_j r_j^2\) and use \(r_i/r_j\le2^{i-j}\) and \(\log(1+x)\le x\). The inner sum in (14) has \(l+15\) scales. Summing over \(j\) costs at most \(C(1+l)^2n\). Summing with weights \(2^{-l}\) proves (13).

\subsection{One finite subgroup for all exponents}\label{one-finite-subgroup-for-all-exponents}

For large \(n\) take the abelian witness with \(G=(\mathbb Z/2)^k\) and \(k=\lfloor n/(64\log 2)\rfloor\). It lives on \(\{\pm1\}^r/G\) with \(r=\lceil32\log|G|\rceil\le n\). The sign changes form a binary linear code \(C\) in \((\mathbb Z/2)^r\). Set \(\Lambda=2\mathbb Z^r+C\), meaning the inverse image of \(C\) under reduction modulo two. The finite subgroup \(\mathbb Z^r/\Lambda\) of \(T_\Lambda\) has distance equal to the square root of minimum Hamming weight in the difference coset. Indeed every odd coordinate costs at least one in squared length, and each binary representative realizes its weight. This is precisely half the sign quotient distance. Pad with unused coordinates if needed. The abelian theorem gives the lower bound simultaneously for all \(q\). Bounded \(n\) only requires a nontrivial finite subgroup and the bound \(c_q\ge1\).

The exponential size is necessary to witness all \(q\) with the same fixed lower constant \(c>0\). Indeed take \(q=\alpha n\) with \(\alpha>0\) small enough that \(c\sqrt{1+1/\alpha}>2\). The distance coordinates of any \(M\) points give distortion at most \(M^{1/q}\) into \(\ell_q^M\), so \(M\ge2^{\alpha n}\) for all large \(n\).

\section{Finite and periodic symmetries together}\label{sec:7}

Write \(Y=T_\Lambda\times\mathbb R^d\) with Euclidean product distance. The lattice has rank \(n\), allowing \(n=0\), and \(d\) is arbitrary. A lattice of rank zero means there is no periodic part.

\begin{statementblock}{Theorem}{periodic}{Periodic measures}

Let a family of finitely supported probability measures on \(Y\) satisfy the minimum-distance coupling hypothesis. For each distinct pair write \(\delta\) for its minimum support distance. Assume a coupling supported at distance \(\delta\) puts mass at least \(\theta\), \(0<\theta\le1\), on pairs \((x,y)\) such that

\[       \min\{\mu(B(x,\delta/256)),\nu(B(y,\delta/256))\}
                                                    \ge e^{-K}\]

with common \(K\ge0\). Then

\[     c_q\le C\theta^{-1/\max(2,q)}
                           \sqrt{1+(n+K)/q}.\]

\end{statementblock}

In particular if a finite group acts isometrically on \(Y\) with orbits of size at most \(m\), its quotient has \(c_q\le C\sqrt{1+(n+\log m)/q}\). Put uniform measure on each orbit and apply a common random group element to a nearest pair. The two costs add inside the square root. The proof does not require equivariance of the projections.

Point masses give the upper bound of the flat torus theorem. The combined dependence is sharp over all such products, even for any prescribed abelian group of order \(m\). Take the torus with its finite lower witness and let the group act only on the Euclidean coordinates by the abelian construction. Fixing either coordinate in turn gives the two lower bounds. Their maximum suffices.

\subsection{Counting the periodic mass}\label{counting-the-periodic-mass}

Keep the \(\mathbb R^d\) factor at every projection, writing \(V_j\) for the enlarged space and \(D_j\) for the same lattice inside it. Set \(T_{s+1}=\infty\) and \(\lambda_{s+1}=\infty\). For \(R\ge T_s\) take \(j(R)=s+1\), leaving only \(\mathbb R^d\). Work with \(q\ge2\). Write \(\tau=e^{-K}\), \(\epsilon=e^{-A' q}\) for a large absolute \(A'\). For a mark \(a=(\mu,x)\) project the measure to \(V_j/D_j\) and lift periodically to \(V_j\), putting the full mass at every lift of an atom. Define \(M_{j,a}(u)\) to be its mass in a ball of radius \(u\) about a lift of \(P_jx\), and put

\[       F_{j,a}(u)=\log\max(\tau,M_{j,a}(u)).\]

At \(j=s+1\) this is the clipped log mass in the remaining Euclidean space, tending to zero as \(u\) tends to infinity. At a fixed \(j\) the periodic lifts of a coupled pair can themselves be coupled periodically with displacement at most \(\delta\). Indeed choose a nearest relative lift of each projected pair and take all its simultaneous translates. This is a locally finite coupling. Use the following marked pseudometric at this projection, with \(d_{D_j}\) the distance in \(V_j/D_j\), including the full Euclidean factor.

\[ d_{*,j}((\mu,x),(\nu,y))
     =\max\{\delta(\mu,\nu),d_{D_j}(P_jx,P_jy)\}.\]

It identifies marks of the same cloud at the same projected point. Centers and coupled lifts can move by at most this distance. In particular a ball mass transfers on increasing its radius by twice that distance.

Build \(Q_R(a)\) by the same weighted logarithmic sum as above with \(F_{j,a}\) replacing \(F_j\), rounding upwards to a dyadic power. The sum of the increments before adding the baseline one, over all dyadic \(R\) for a fixed mark, is \(O(n+K)\). To see this, (14) has a correction at the lower endpoint. The right side acquires the term

\[ -(l+15)\sum_j\big(F_{j,a}(0)-F_{j+1,a}(0)\big)
                    =-(l+15)F_{1,a}(0)\le(l+15)K .\]

Here set \(F_{s+2,a}=0\). Sum over \(1\le j\le s+1\) and include \(F_{s+1,a}\) as the last difference against zero with \(T_{s+1}=\infty\). It has no upper endpoint contribution. The functions are constant near zero because each projected measure has finite support. The fiber estimate for \(F_{j,a}-F_{j+1,a}\) still holds. Apply it to every original atom separately, multiplying by its mass and adding. The maximum with \(\tau\) preserves this inequality since the fiber bound is at least one. The proof works with the enlarged endpoint radii \(R/256\) and \(2^{l+9}R\) as well.

\subsection{Choosing observations}\label{choosing-observations}

For activation require \(M_{j,a}(R/128)\ge\tau\) and at least one of the following two conditions.

\begin{itemize}
\tightlist
\item
  \(\lambda_j\le 2^{20}R\).
\item
  For some level \(v=(1+\epsilon)^{-k}>\tau\) with \(k\ge0\), the ordinary quantile radius in the projected product \(V_j/D_j\) lies in \([R/64,2^{17}R]\).
\end{itemize}

Use the cloud weights \(w_{R,Q}\) defined by \(d_{*,j}\)-distance to active marks with that \(Q\). The first condition occurs at \(O(n)\) scales by the proof of (13), enlarging the fixed upper multiplier from \(256\) to \(2^{22}\). In the second condition each ordinary quantile radius is nonincreasing as \(j\) increases, because the projections contract. It is also \(2\)-Lipschitz in the mark for fixed \(j\). Hence for a fixed mark to have positive weight via this condition the radius must lie in \([R/128,2^{18}R]\), possible at only a bounded number of dyadic scales per level. This gives at most \(C(n+1+Ke^{A'q})\) scales in all.

Pay twice the maximum for the dyadic \(Q\) at each scale. As in the cloud argument, the denominator at a nearby active mark is at least \(\max(\tau,M_{j,a}(R/256))\) and the numerator at most \(M_{j,a}(2^{l+9}R)\). The preceding sum thus gives

\[ \sum_{R,Q:w>0}Q\le C(n+1+Ke^{A'q}),\qquad
 \max_{w>0} Q\le C(n+1+K).\]

The second bound follows by considering a single baseline and the sum of all nonnegative increments. As in the cloud proof, take

\[  R(\int w_{R,Q}(\mu,x)^q p_{P_jx}\,d\mu(x))^{1/q},\quad \sigma=R/(B\sqrt{Q+q}).\]

Here \(p_z\) is the Gaussian density folded modulo \(D_j\), obtained by summing all translates on a fundamental cell. This contracts distances of roots, since the folded root is the \(\ell_q\) norm over the fiber. Include the barycenter of the remaining \(\mathbb R^d\) factor as a separate coordinate. The cloud Lipschitz calculation with \(n+1+K\) in place of \(1+K\) gives \(C\sqrt{1+(n+K)/q}\).

\subsection{Why the lower test stays in the same projection}\label{why-the-lower-test-stays-in-the-same-projection}

Choose \(R_0\le\delta<2R_0\) dyadically and set \(j=j(R_0)\). Every projected cross-distance is at least \(0.99\delta\) by the squared drop inequality, and every coupled distance is at most \(\delta\). Keep the pairs meeting the mass condition. If \(\lambda_j\le 2^{20}R_0\), each of their marks is active at \(R_0\) and the nearby test below suffices.

Otherwise let \(t=\delta/64\) and orient the pairs by the smaller \textbf{projected} ball mass at radius \(t\). Keep one orientation of mass at least \(\theta/2\). Write \(b\) for the smaller mass, so \(b\ge\tau\). If \(b<1\), take the smallest level above \(b\) and let \(r\) be its ordinary projected quantile radius. If \(b=1\) put \(r=\infty\). In both cases the ordinary ball mass is at most \((1+\epsilon)b\) at radii below \(r\).

If \(b=1\) and \(j=s+1\), the projected barycenters are at least \(0.99\delta-2t\) apart, so we are done. If \(r\le2^{15}\delta\), use \(R_0\). Otherwise use the largest dyadic \(R\le\min(r,\lambda_j)\). This is at least \(R_0\) and below \(T_j\), so \(j(R)=j\). We have \(R>2^{14}\delta\) and \(\lambda_j\ge R\). Activation holds by the quantile condition if \(r\le\lambda_j\), and by the lattice condition otherwise. In all cases the mass threshold holds by projection and \(R/128\ge\delta/256\). One of the nearby and gap cases receives mass at least \(\theta/4\).

At a nearby coordinate take maximal \(R/16\)-separated nets on the two \textbf{periodic lifts} of the positive-weight atoms. When several original atoms project to one point, a positive weight of any preimage suffices. The cloud packing argument applies to the periodic masses by the same ball transfers and the definition of \(Q\). The two supports are separated by at least \(0.99\delta\). Thus nearest-center classification has error at most \(e^{-2A'q}\) at every lifted mean.

This classifier may not be periodic. Let \(f\) be its indicator of the first side. On a fundamental cell average \(f(v+w)\) over \(w\in D_j\) with basis coefficients in \([-M,M]\), then extend the average periodically. For each fixed \(v\) this differs from the average at the unreduced \(v\) by \(o(1)\) since any fixed translation changes a vanishing fraction of the averaging box. Dominated convergence gives the same conclusion under each Gaussian. There are only finitely many projected means for this pair modulo the lattice, so one \(M\) yields error at most \(e^{-A'q}\) on every component. Use the resulting test in \([0,1]\) by multiplying both roots by the \(q\)th root of the test and comparing the norms. Choose the side of greater total weighted mass and take roots as in the nearby cloud test. The winning masses sum to at least \(\theta/4\) over \(Q\).

At a gap coordinate choose the \(R/3\)-separated centers and the added \(R/16\)-net of the cloud argument on the projected product. Lift the entire configuration periodically. The separation survives because \(\lambda_j\ge R\), and ordinary and periodic ball masses agree for radii less than \(R/2\). For each center keep a chosen mark and a coupled partner at projected distance \(d_i\in[0.99\delta,\delta]\), choosing their nearest relative lifts. Use the same bisector cells as in the cloud argument, now with all translates of all centers. These cells tile up to null boundaries, and each projects injectively up to such boundaries because distinct translates have disjoint interiors. Integrating projected densities over a projected test set inside one such cell equals integrating the periodic mixture over its chosen lift.

The small shift proof therefore applies in each lifted cell. More explicitly the core consists of pairs within \(t\) of the respective lifted means. A partner of a point in the second ball is within \(2\delta+t<R/3\) of the first center. The core thus has mass at least \((1-\epsilon)b_i\) as before. The weight for the first endpoint is at least \(1-4096t/R\) because \(d_{*,j}\) uses projected distance. The corresponding claim in the original marked metric could fail for widely separated points that become neighbors in projection.

In the tail test take direction \((x_i-y_i)/d_i\) for the chosen lifts, retaining the threshold \(2\sigma\sqrt q-\delta/16\). The first Gaussian mass is at least \(G_q\) and the other is at most \(G_q\exp(-\delta\sqrt q/\sigma)\) since \(d_i-t-\delta/16>\delta/2\). All paired distances in the periodic coupling are at most \(\delta\), which suffices for the small-change estimate. The annular mass estimate uses \(M_{j,a}\) in place of ordinary mass at large radii. The denominator at \(R/128\) is still at most \((1+\epsilon)b_i\). These are precisely the bounds for the multiplicative comparison in the cloud proof. Its summation over disjoint projected cells and coordinates gives the lower Lipschitz constant \(c\theta^{1/q}\). The Hilbert case again supplies the claim for \(q<2\).

\section{A bound independent of the size of the group}\label{sec:8}

A screw motion advances along a line and rotates the normal plane through a fixed angle. On a cylinder of radius \(r\) the quotient is comparable to a flat torus. Unrolling the cylinder makes the circumference \(2\pi r\) and the sideways part of the screw displacement proportional to \(r\). A separate embedding of each torus says nothing about two points on neighboring cylinders. We will use the same noisy observation on every cylinder and let the torus decide only when to observe.

\begin{statementblock}{Theorem}{dimension}{Abelian actions in fixed dimension}

For \(d\ge1\) and \(1\le q<\infty\), over closed abelian groups of Euclidean isometries,

\[ \sup_{\Gamma} c_q(\mathbb R^d/\Gamma)
               \asymp\sqrt{1+d/q}.\]

The same order holds if only finite abelian groups are allowed.

\end{statementblock}

For the lower bounds use the torus theorem and, in the finite case, the sign representation used in its proof. For the upper bound we give a finer parameter. Consider the action on

\[  \mathbb R^a\times\prod_{i=1}^b\mathbb C^{m_i}\]

by translations and scalar rotations from a closed subgroup \(H\) of \(\mathbb R^a\times(\mathbb R/2\pi\mathbb Z)^b\). Suppose the translations span \(\mathbb R^a\). The quotient group of parameters

\[       T=\big(\mathbb R^a\times(\mathbb R/2\pi\mathbb Z)^b\big)/H\]

is a torus. Indeed the translation image is closed by compactness of the rotation factors and contains a full lattice. Equivalently the inverse image of \(H\) in \(\mathbb R^{a+b}\) is a vector space plus a lattice in its orthogonal complement. We prove the upper bound with \(k=\dim T\) in place of \(d\), independently of all multiplicities \(m_i\).

This includes the stated case. Simultaneously diagonalize the commuting linear parts, using complex lines for rotation planes and including real sign spaces in their complexifications. On a nontrivial character space the translation terms satisfy \((1-\chi(h))v(g)=(1-\chi(g))v(h)\) by commutation. Choosing \(\chi(h)\ne1\) gives a common center. Only the fixed space has translations left. Split off its directions orthogonal to their span as a Euclidean factor. The remaining parameters form a closed group since convergence of parameters gives convergence of isometries. The original quotient embeds isometrically in this model with the Euclidean factor and \(k\le a+b\le d\). A Euclidean factor can be put back at constant cost by a two-term \(L_q\) sum and Gaussian projections.

\subsection{Which scales a torus needs}\label{which-scales-a-torus-needs}

Work first with positive block norms \(r_i\). Fix a complex line in each block. At fixed radii \(r\) on these lines use the flat distance \(d_r\) on \(T\) given by weighting the angular coordinates by \(r_i\) before taking the quotient. Thus we project off the continuous period space in these weighted coordinates and divide by the projected lattice. Write \(|w|_r=d_r(0,w)\). Chord and arc lengths give

\[  (2/\pi)d_r\le d_{\rm orbit}\le d_r,\qquad
  \big||w|_r-|w|_{r'}\big|\le\pi\|r-r'\|_2 .\]

For the second estimate reduce each angular difference to \([-\pi,\pi]\) before taking the infimum.

Mark a dyadic \(R\) if some point of order two has length in \([R,2R)\). Suppose at every marked scale a translation-invariant pseudometric separates every shift of length at least \(R/16\) by at least \(R/2\). Then their supremum dominates \(c d_r\).

Indeed, for \(|w|_r=\delta>0\) subtract from \(w\) half a shortest lift of \(2w\). The remainder \(v\) satisfies \(2v=0\) and

\[      |w|_r\le |v|_r+\tfrac12|2w|_r,\quad |v|_r\le2|w|_r .\]

Iteration and boundedness show that some order-two point has length at least \(\delta/2\). Let \(t\) be the least order-two length at least \(\delta/4\), and take \(R\le t<2R\). Let \(M\) be the first power of two from \(1\) onward with \(M\delta\ge R/4\). For every earlier power \(m\) the remainder for \(mw\) has length at most \(2m\delta<R/2\), hence less than \(\delta/4\) by minimality. Iterating the first inequality gives \(|Mw|_r\ge M\delta/2\). The test at \(R\) therefore separates \(w\) by at least \(R/(2M)\gtrsim\delta\) by the triangle inequality. Here \(R>\delta/8\) also covers \(M=1\).

\subsection{Testing the shift in the original space}\label{testing-the-shift-in-the-original-space}

Take \(q\ge2\). Add isotropic Gaussian noise of standard deviation \(\sigma\) to a representative in the original product and observe its \(H\)-orbit. The law is independent of the representative. Write \(U_\sigma(x)\) for its density to the power \(1/q\), relative to the image of a fixed nondegenerate Gaussian under the quotient map. All the laws are equivalent. Pushing forward contracts distances of roots by the conditional \(L_q\) triangle inequality. Thus these unit vectors have Lipschitz constant at most \(C/(\sigma\sqrt q)\) by the Gaussian derivative estimate. Their distances are invariant under simultaneous translations and block rotations, including unitary changes of basis. Indeed the distance of two roots is independent of the common dominating measure.

For each \(r,R\) with an order-two length in \([R/2,3R]\) we claim there is a dyadic \(P_R(r)\ge1\) such that

\[   \sum_R P_R(r)\le C k ,\]

and, at \(\sigma=R/(B\sqrt{P_R(r)+q})\) with an absolute large \(B\), every shift in \(T\) of length at least \(R/32\) has root distance at least \(3/4\) on this slice.

Apply the lattice construction (12)-(13) to \((T,d_r)\) at \(S=R/64\). The diameter bound from the squared drops gives \(S<T_s\). Projection at \(j(S)\) loses at most \(S/100\) in distance. The order-two point projects to a nonzero point killed by two. Doubling a shortest projected lift gives a nonzero lattice vector of length at most \(6R\). Thus the scale is counted by (13) with \(64\) enlarged to \(384\) and the numerator multiplier \(256\) enlarged to \(1024\). Take \(P_R(r)\) to be the upward dyadic rounding of that packing cost. This proves the sum bound.

To see what the noise does, project each observed complex block to the chosen line and take its angle. Together with the noisy real coordinates this defines a point of \(T\), independent of the representative almost surely. Before reducing by periods the errors in the weighted coordinates are independent, symmetric and subgaussian at scale \(C\sigma\). Indeed for planar Gaussian noise \(Z\) the principal angle satisfies \(r_i|\arg(r_i+Z)|\le\pi|Z|\). The Gaussian tail and symmetry give a moment generating function bounded by \(\exp(C\sigma^2 u^2)\) at argument \(u\) by expansion in even moments. Independence gives the same bound in each unit direction, also after both orthogonal projections.

The two projected means have distance at least \(S\). Take a maximal \(S/16\)-separated net in the lifts of each. In a ball of radius \(2^{l+2}S\) each net has at most \(\exp(C2^l P_R(r))\) centers. Indeed translating each center by lattice vectors of length at most \(S/128\) gives disjoint sets, and subtracting a common center puts the union inside the lattice ball of radius \(2^{l+4}S\). Apply the packing cost at \(S\). The bisector estimate with the subgaussian tail thus gives error at most \(e^{-10q}\) at every true lift for sufficiently large \(B\). As in periodic classification, average the test over growing lattice boxes to get a test in \([0,1]\) on the projected torus with error at most \(e^{-5q}\) on both means. The difference of the roots of the two success-region masses is at least \(3/4\). This proves the claim.

\subsection{Transferring the cost between cylinders}\label{transferring-the-cost-between-cylinders}

Choosing the packing cost itself as a function of \(r\) might lead to abrupt changes. Instead, where \(R\) is marked, choose the least dyadic \(Q\ge1\) for which \(U_{R/(B\sqrt{Q+q})}\) separates every shift of length at least \(R/16\) by at least \(1/2\). This decision is independent of the chosen lines. Let \(E_{R,Q}\) be the set of radii making that choice. Use the coordinate

\[ R w_{R,Q}(r)\,U_{R/(B\sqrt{Q+q})}(x),\qquad
 w_{R,Q}(r)=\left(1-\frac{L\sqrt{1+Q/q}}R
                       \operatorname{dist}(r,E_{R,Q})\right)_+ ,\]

omitting empty sets. Here \(L\) is a sufficiently large absolute constant chosen after \(B\).

Whenever this weight is positive, some \(r'\in E_{R,Q}\) lies within \(R/(L\sqrt{1+Q/q})\). Hence \(r\) has an order-two length in \([R/2,3R]\). In fact \(Q\le P_R(r)\). Otherwise test at the smaller budget \(P_R(r)\). Each shift of length at least \(R/16\) at \(r'\) has length at least \(R/32\) at \(r\). Moving both endpoints between the slices along their rays costs in root distance at most

\[    C B\sqrt{1+P_R(r)/q}\,\|r-r'\|_2/R < 1/4 .\]

This contradicts minimality at \(r'\). In particular we have charged every positive weight to a packing cost on the current torus, even if the nearby torus has a different lattice filtration.

Each coordinate has Lipschitz constant \(C_L\sqrt{1+Q/q}\). Summing the dyadic budgets at each scale costs at most twice their maximum, so at a point \(\sum_{w>0}Q\le C k\). As in the cloud argument the \(L_q\) sum has Lipschitz constant \(C D\), where \(D=\sqrt{1+k/q}\). Indeed apply \((1+Q/q)^{q/2}\le 2Q(1+C k/q)^{q/2-1}\) at both endpoints and use boundedness of \(q^{1/q}\). On every fixed slice the marked coordinates give exactly the pseudometrics required above. Thus the map dominates a constant times the orbit metric there.

To compare different slices, add \(D\) times the Hilbert coordinate

\[                   (x_i x_i^*/r_i)_{i=1}^b\]

with the Hilbert-Schmidt norm, embedded isometrically in \(L_q\). Its unscaled distance lies between \(h\) and \(\sqrt2 h\), where \(h\) is the least Euclidean distance between the complex parts after independent phase rotations. Indeed the cross term in each squared distance uses the squared absolute inner product of unit directions instead of its absolute value. Move the second point by \(h\) to the first slice, keeping its real coordinates and choosing nearest phases. The original orbit distance is therefore at most a constant times the distance of the observation vectors plus \(C D h\). The added coordinate pays for the latter. Extension by continuity includes zero radii. For \(q<2\) again use the Hilbert result.

\section{Prescribing both the dimension and the order}\label{sec:9}

A sign action on a sphere can have fixed points. For a free cyclic action the weights must all be units modulo the group order. There is a second difficulty. When the order grows much faster than the dimension, the nearest orbit point can be very close. We will show that the walk needed for the lower bound becomes cheaper by the same factor.

\begin{statementblock}{Theorem}{lens}{Round lens spaces}

Among round lens spaces obtained by free diagonal actions of the cyclic group of order \(N\) on the unit sphere in \(\mathbb C^d\), the worst distortion into \(L_q\) has order

\[                  \sqrt{1+\min\{d,\log N\}/q}.\]

Independent uniform unit weights witness this simultaneously for \(1\le q<\infty\) with probability at least \(1-e^{-cd}\).

\end{statementblock}

Chord and geodesic distances on a round sphere differ by at most a factor of \(\pi/2\), also on taking orbit minima. The upper bound follows by restricting the two Euclidean estimates. For the lower bound assume \(r=\min\{d,\lfloor(\log N)/10\rfloor\}\) is sufficiently large. Smaller values follow from distortion at least one. Put

\[  B=N^{1/r},\quad R=\sqrt r B/100 .\]

Use the first \(r\) coordinates only. On each the generator multiplies by \(\exp(2\pi i w_j/N)\) for the chosen unit \(w_j\). This is free since each individual multiplier has order \(N\).

\subsection{Random unit weights}\label{random-unit-weights}

With probability at least \(1-Ce^{-cr}\) there is no nonzero \(k\in\mathbb Z^r\) of norm at most \(R\) with \(\sum_j k_j w_j=0\bmod N\). For support size at most two there are \(O(r^2 R^2)\) candidates and conditioning on all but one involved weight gives probability at most \(R/\varphi(N)\) for each. This suffices since \(\varphi(N)\ge\sqrt{N/2}\) by prime powers and \(B\ge e^{10}\).

For larger supports write \(k=a z\) with \(a\) the positive greatest common divisor. Put \(M=N/\gcd(a,N)\). We must have \(\sum_j z_j w_j=0\bmod M\). The reductions are independent uniform units at each maximal prime power in \(M\). For \(p^e\) such a prime power let \(j\) count coefficients nonzero modulo \(p\). Primitivity gives \(j\ge1\). The local probability is

\[             p^{-e}\left(1+\frac{(-1)^j}{(p-1)^{j-1}}\right).\]

Indeed every nontrivial additive character modulo \(p\) has average \(-1/(p-1)\) on the units. Average over all characters, then lift using one invertible coefficient.

For \(j=1\) the probability vanishes. The correction factors for \(j\ge3\) have product bounded by an absolute constant since \(\sum_{n\ge1}n^{-2}<\infty\). When \(j=2\), at least one nonzero integer entry of \(z\) is divisible by \(p\). Consequently the probability for \(k\) is at most

\[        \frac{Ca}N\prod_i F(z_i),\qquad
        F(0)=1,\quad F(t)=|t|/\varphi(|t|)\quad(t\ne0).\]

The mean of \(F\) over positive integers up to \(x\) is bounded. Indeed \(F(t)\) is the sum of \(1/\varphi(u)\) over squarefree divisors \(u\) of \(t>0\). Thus

\[ \sum_{1\le t\le x} F(t)
       \le x\prod_p(1+1/(p(p-1)))\le e x .\]

For \(v=B/(100a)\) partial summation against the Gaussian gives \(\sum_{t\in\mathbb Z} F(t)e^{-t^2/v^2}\le1+e\sqrt\pi v\). On \(\|z\|_2\le R/a\) we have \(e^{r-\|z\|_2^2/v^2}\ge1\), so the sum of the products over this ball is at most \([20\max\{1,v\}]^r\). Summing over \(a\le R\) bounds the failure probability from larger supports by

\[       C 20^r\left(R^2/N+100^{-r}\sum_{a\ge1}a^{1-r}\right)
                            \le C'e^{-c r}.\]

\subsection{A shorter walk on a denser orbit}\label{a-shorter-walk-on-a-denser-orbit}

Use the product of \(r\) unit circles, with unscaled Euclidean distance. By the volume of a ball in angle coordinates and the arc comparison, the Haar mass within distance \(u\) of any point is at most \((Cu/\sqrt r)^r\). Since \(N=B^r\), some shift \(T\) stays at distance at least \(c\sqrt r/B\) from the whole orbit of the identity. It moves every point by at least this distance in the quotient.

For \(2\le q\le r\) add independent Gaussian angles of variance \(L q/(r B^2)\), where \(L\) is a large absolute constant. The multiplier on each nonconstant invariant frequency is at most \(\exp(-Lq/20000)\) on the high probability event. The \(q\)th moment norm of the step length is at most \(C\sqrt{Lq}/B\), since the Euclidean norm of a standard \(r\)-dimensional Gaussian has \(q\)th moment norm at most \(\sqrt r+C\sqrt q\). The spectral comparison for the abelian lower bound applies verbatim with Haar measure and \(J\) the average over the entire torus. Indeed the multiplier estimate on nonconstant frequencies gives the required \(L_2\) bound by Parseval. Comparing the shift to the step gives distortion at least \(c\sqrt{r/q}\). For \(q<2\) use the walk at exponent two and the same Hilbert embedding of the snowflake. For \(q>r\) the trivial bound suffices. Divide by \(\sqrt r\) and append zeros to place the witness on the sphere.

Finally partition the coordinates into \(\lfloor d/r\rfloor\) disjoint blocks of size \(r\), ignoring any remainder. The frequency tests on these blocks are independent. Each coordinate subsphere is invariant and its quotient embeds isometrically in the full quotient. One good block suffices, so the failure probability is at most \(e^{-cd}\) after adjusting the constant. This probability concerns the weights, without any assertion of uniformity over isometry classes.

\section{The cost of passing to commuting motions}\label{sec:10}

Let \(\Gamma\) be a closed group of isometries of \(\mathbb R^d\) whose identity component is solvable. After removing translation directions without changing the quotient metric, we will find a normal abelian subgroup of index at most \(\exp(Cd\log(2d))\). This includes every discrete action, with or without fixed points. For complete connected flat orbifolds, \href{https://arxiv.org/pdf/1507.08211\#page=4}{Eriksson-Bique, Theorems 1.5 and 4.6} obtains a finite-dimensional target with distortion bounded by \(\exp(O(d^4\log(2d)))\). We give the finite-dimensional version of our estimates in Section 14. Even a single screw motion may involve an irrational rotation. Passing to a finite cover need never remove that rotation.

\subsection{Removing continuous translations}\label{removing-continuous-translations}

Let \(P\) be the space of vectors \(v\) for which translation by \(tv\) belongs to \(\Gamma\) for every real \(t\). Conjugation shows that all linear parts preserve \(P\). Project the action onto \(P^\perp\). The quotient metric is unchanged since a translation in \(P\) can eliminate the entire discrepancy in \(P\). The image group is closed. Indeed any convergent sequence in the image has lifts with zero translation component in \(P\), and these have a convergent subsequence by compactness of the orthogonal group. The same argument shows that the image of the identity component is open in the image group. Otherwise a sequence outside it would converge to the identity, and the corresponding lifts along a subsequence would eventually lie in one component meeting the kernel. Here we use that closed subgroups of Euclidean isometries are Lie groups, so components are open. Thus the new identity component is the image of the old one and is still solvable.

Repeat until \(P=0\), decreasing dimension at each step. A zero-dimensional quotient is immediate. Retain the notation \(\Gamma\) in the remaining space and put \(A=\Gamma^0\). The Lie algebra of \(A\) injects into the skew matrices by the linear-part map, since its kernel generates pure translations. A solvable subalgebra of the skew matrices is abelian. Indeed the trace inner product is invariant, so every abelian ideal is central. Its bracket with the algebra lies in the ideal and is orthogonal to it. The last nonzero derived ideal would then be central and orthogonal to all commutators, impossible if the algebra were nonabelian. Hence \(A\) is abelian.

In particular for connected solvable groups the dimension theorem already gives the upper bound \(C\sqrt{1+d/q}\). Even a single circle attains this order in the worst case. Take the finite abelian witness for the group \(G\) of \(m\)th roots of unity on \(\mathbb C^r\). Its diagonal action extends to a circle action \(\rho(t)\) by lifting the exponents to integers. On \(\mathbb C^r\oplus\mathbb C\) let \(t\) act by \((z,w)\mapsto(\rho(t)z,t^mw)\). For the points \((z,M)\) the squared orbit distance is

\[ \min_{|t|=1}
   \big(\|z-\rho(t)z'\|^2+M^2|1-t^m|^2\big).\]

As \(M\) increases this tends to the squared \(G\)-distance. Indeed every limit point of minimizers lies in \(G\) by the penalty term. One \(M\) retains all distances of the finite witness within a factor two simultaneously for all \(q\). Choose \(\log m\) a sufficiently small constant times \(d\) up to rounding, so \(2r+2\le d\), and add trivial directions. For bounded \(d\) the lower bound one suffices.

\subsection{The discrete part of the action}\label{the-discrete-part-of-the-action}

Split the space for \(A\) as in the dimension theorem. Its linear parts fix a common space \(V\) pointwise, taken maximal. On \(V^\perp\) the projected action has a unique common fixed point, which we take as origin. Normality of \(A\) makes both directions invariant under the linear parts of \(\Gamma\) and forces the full group to fix that origin on \(V^\perp\). The translations of \(A\) on \(V\) fill a vector subspace \(W\), since they form the image of a connected Lie group in a vector group. This subspace too is invariant under the linear parts.

The image on \(V\cap W^\perp\) is discrete. For a convergent sequence of images, choose lifts with zero translation in \(W\) by multiplying by elements of \(A\). Their translation vectors are bounded, so a subsequence converges in \(\Gamma\). Eventually these lifts lie in one component, hence have equal images.

By \href{https://doi.org/10.1007/s00041-023-10050-2}{Schmidt and Steinbach, Theorems 2.2 and 2.4}, after conjugacy this discrete action splits into orthogonal maps on one factor and a crystallographic action on a core \(\mathbb R^a\). The core translation lattice has finite index in the core image. Its point group has order at most \(\exp(Ca\log(2a))\) for \(a>0\), and is trivial for \(a=0\). Indeed its matrices preserve the lattice, so their traces are integers from \(-a\) to \(a\), reaching \(a\) only at the identity. For each element \(g\) the polynomial

\[            \prod_{j=-a}^{a-1}(\operatorname{tr}(g^{-1}X)-j)\]

is supported on \(g\) on this group. The dimension of polynomials of degree at most \(2a\) in \(a^2\) variables gives the bound.

For the full group take the core \(W\oplus\mathbb R^a\). The kernel of the permutation of the at most \(d\) distinct character spaces of the linear parts of \(A\) in the complexification centralizes these linear parts. For \(g\) in this kernel the commutator \(ghg^{-1}h^{-1}\) is a translation for each \(h\in A\). By connectedness and \(P=0\) it is trivial. Projecting to \(W\) now shows that \(g\) acts there by translation. Intersect this kernel with the kernel of the point action on \(\mathbb R^a\). We obtain a normal subgroup \(\Gamma_0\) of index at most \(\exp(Cd\log(2d))\) acting by translations on the full core. The translations span it since they include \(W\) and project onto a finite-index sublattice on the discrete core.

\subsection{Controlling the rotations}\label{controlling-the-rotations}

The closure \(K\) of all linear parts is a compact Lie group. Its identity component \(T\) lies in the closure of the linear parts of \(\Gamma_0\), a closed finite-index subgroup. All commutators in that subgroup belong to the linear image of the kernel of the full core action, since this kernel is compact. The kernel acts orthogonally with zero translation. Its identity component lies in \(A\) and hence is abelian. By connectedness every commutator in \(T\) belongs to this abelian component. Thus \(T\) is solvable and by the trace argument abelian, hence a torus.

We give the index argument explicitly, in the spirit of \href{https://arxiv.org/pdf/1507.08211\#page=36}{Eriksson-Bique, Lemma 3.32}. First \(K=TF\) for some finite subgroup \(F\). Write \(P=K/T\) and \(m=|P|\). Choose lifts \(s_x\) with \(s_1=1\). Using additive notation in \(T\), let \(s_xs_y=c(x,y)s_{xy}\). Pick \(b(x)\in T\) with \(m b(x)=\sum_{z\in P} c(x,z)\) and \(b(1)=0\). Associativity gives

\[   c(x,y)+c(xy,z)=x c(y,z)+c(x,yz),\]

where \(x\) acts by conjugation. Summing in \(z\) shows that replacing \(s_x\) by \((-b(x))s_x\) makes each new error killed by \(m\). These new lifts together with \(T[m]\) generate the required finite subgroup.

By \href{https://doi.org/10.1515/jgt.2007.032}{Jordan\textquotesingle s theorem with the bound of Collins}, \(F\) has an abelian normal subgroup of index \(\exp(O(d\log(2d)))\). Intersect it with the kernel of the permutation action on the at most \(d\) distinct character spaces of \(T\) in the complexification. This costs at most \(d!\). The resulting subgroup centralizes \(T\), so its product with \(T\) is abelian and normal in \(K\), with the same index bound. Pull back under the linear-part homomorphism and intersect with \(\Gamma_0\). The resulting normal subgroup is abelian since its core translations and its normal rotations commute separately. It is closed and its index is still at most \(\exp(Cd\log(2d))\). Its translations still span the full core, since each translation from \(\Gamma_0\) has a positive multiple in this subgroup.

\section{A single observation for finite and continuous choices}\label{sec:11}

To separate two orbits we must now distinguish both a continuous phase and one of finitely many choices. The most difficult case is a small shift observed at much larger noise. We will amplify the shift until it is visible, then recover a test of the original shift by telescoping. The test must retain enough probability on one side to be useful after averaging over the finite choices.

Let \(Y\) be the quotient of \(\mathbb R^a\oplus\bigoplus_{i=1}^b\mathbb C^{m_i}\) by a closed group \(H\) of translations and scalar block rotations as in the dimension theorem. Thus the translations span \(\mathbb R^a\), and

\[             T=(\mathbb R^a\times\mathbb T^b)/H\]

is a torus of dimension \(k\), with \(\mathbb T\) the circle in radians. Use positive block norms for now. For \(x\in Y\) write \(r=r(x)\) for these norms and \(|\alpha|_r\) for the flat length of \(\alpha\in T\) at these norms. Let \(\mathcal X\) be a family of uniform laws on at most \(m\) points each of \(Y\). Require the following.

\begin{itemize}
\tightlist
\item
  Each pair has a coupling at the minimum distance \(\delta\) between the two supports.
\item
  In any one law \(\mu\), the masses of balls centered at its atoms depend only on the radius, and the flat tori \((T,|\cdot|_{r(x)})\) for its atoms are mutually isometric by group isomorphisms.
\end{itemize}

\begin{statementblock}{Theorem}{combined}{Clouds with isometric phase tori}

For \(1\le q<\infty\),

\[   c_q(\mathcal X,\delta)\le C\sqrt{1+(k+\log m)/q}.\]

\end{statementblock}

The second hypothesis holds for the coset clouds needed below. It lets one choose common observation weights for all atoms of one law. An embedding of \(Y\) followed by the Hilbert cloud theorem would have to address two separate difficulties. Embedding may change the closest pairs, and even if these survive one pays for the two distortions multiplicatively. We use the same Gaussian for the test on a torus and the comparison between clouds.

\subsection{A gap in lengths removes a whole lattice}\label{a-gap-in-lengths-removes-a-whole-lattice}

For a flat torus with lattice \(\Lambda\) write \(T[2]\) for the subgroup killed by doubling. Its largest length is at least half the diameter. Indeed subtract half a shortest lift of twice a point of maximal length from that point.

Suppose \(T[2]\) has no length in \([u,S)\) where \(0<u<S/100\). One can project away a subspace, decreasing every squared length by at most \(4u^2\), so that the new lattice has shortest length at least \(S/8\) (possibly infinite).

To see this, let \(\Lambda_0\) be generated by lattice vectors of length at most \(S/4\). Points of \(T[2]\) of length below \(u\) form a subgroup by the gap. For each such point double a shortest lift, obtaining a vector of \(\Lambda_0\) of length below \(2u\). The classes of these vectors in \(\Lambda_0/2\Lambda_0\) form a subgroup. Indeed the sum of two vectors minus the vector representing the sum lies in \(2\Lambda\) and its half has length below \(3u\), so belongs to \(\Lambda_0\). Each generator of \(\Lambda_0\) is represented too. Halve it in the original torus and take the short lift, using the same argument with \(S/8+u<S/4\). Thus every order-two point of the torus of \(\Lambda_0\) in its span has length below \(u\). Its covering radius is at most \(2u\) by the diameter observation.

Project away this span. A lattice vector with projection shorter than \(S/8\) can be corrected by \(\Lambda_0\) to length less than \(S/8+2u<S/4\), so its projection is zero. This proves the systole bound and discreteness. Correcting a nearest lift the same way gives the asserted squared loss.

\subsection{A common cost for two projections}\label{a-common-cost-for-two-projections}

Fix a small dyadic constant \(\beta>0\), to be chosen below. Use the filtration of (12) in the lattice count at dyadic scale \(R\), taking the constant in its thresholds sufficiently large that the projected length loss is at most \(\beta R/10^4\). Write \(D\) for the projected lattice, zero if all directions have been discarded. The lattice in the discarded space has covering radius at most \(\beta R/10^4\) by the same successive nearest-lift corrections. Let \(P_R(r)\) be the least dyadic number at least

\[  1+\sum_{l\ge0}2^{-l}\log
       \frac{|D\cap B(0,2^{l+8}R)|}
            {|D\cap B(0,2^{-14}\beta R)|}.                     \tag{15}\]

Minimize over choices of filtration at each scale so this depends only on the flat torus. Indeed a group isometry lifts to an orthogonal isomorphism of the two lattices by lifting to the Euclidean universal covers at zero. With this convention

\[       \sum_{R\in I}P_R\le 2|I|+C_\beta k                     \tag{16}\]

for every finite set \(I\). Indeed bound the minimum by one fixed filtration and apply (14) for all scales, changing the fixed multipliers and paying a factor of two for rounding. The number of scales with a length of \(T[2]\) between \(R/2\) and \(3R\) is \(O_\beta(k)\) as in the dimension theorem.

There is a second use for (15). If the gap lemma applies at \(S=R/2\), write \(\Lambda'\) for its projected lattice. Then

\[        \log|\Lambda'\cap B(0,2^{l+2}R)|\le 2^l P_R(r)
                 \quad(l\ge0).                                \tag{17}\]

Indeed the lattice in the discarded space of the filtration is generated by vectors of length at most twice its covering radius, so lies in \(\Lambda_0\). For the generation claim, subdivide the segment to any lattice point and choose nearest lattice points at the subdivision points. Their successive differences have length at most twice the covering radius plus the mesh. Use discreteness to remove the mesh. Thus projection to \(\Lambda'\) factors through \(D\). Each counted vector has a lift in \(D\) of length at most \(2^{l+2}R+2u\) by correction with \(\Lambda_0\). Every vector of \(D\) counted by the denominator projects to zero by the systole bound. Adding these vectors to the chosen lifts gives disjoint sets in the numerator, proving (17).

\subsection{One noisy observation}\label{one-noisy-observation}

Take \(q\ge2\). Let \(A(x)\) be the shape coordinate \((x_i x_i^*/r_i)_i\) of the dimension theorem. For any \(x,y\), there is \(y_*\) on the shape fiber of \(x\) with \(d_Y(y,y_*)\le\|A(x)-A(y)\|\). Keep the real coordinates of \(y\) and align the blocks of \(x\) individually to those of \(y\). Also \(A\) is \(\sqrt2\)-Lipschitz.

Use the joint law \(P_x\) of

\[                     ([x+\sigma Z]_H,A(x)+\sigma Z')\]

for independent standard real Gaussians, with a fixed positive dominating density as in the dimension theorem. For \(h=d_Y(x,y)\) and any event \(E\),

\[ \|P_x^{1/q}-P_y^{1/q}\|_q\le C h/(\sigma\sqrt q),\qquad
 P_y(E)\le e^{C h^2/\sigma^2}P_x(E)^{1/2}.                     \tag{18}\]

Use closest representatives. Their combined mean difference has length at most \(\sqrt3h\). The first estimate is the Gaussian derivative bound and contraction under observation, the second is Cauchy-Schwarz applied to the Gaussian likelihood ratio.

Fix a dyadic budget \(Q\ge1\) with \(\sigma=R/(B\sqrt{Q+q})\). Here \(B\) is sufficiently large in terms of fixed constants. Write \(s=\sigma\sqrt q\). Suppose that a reference list of positive radii \(r'\) satisfies

\[            \|r'-r(x)\|\le \eta s,\quad P_R(r')\le Q          \tag{19}\]

for a small absolute \(\eta>0\). We need two tests.

\textbf{Distant means.} For any \(y\) with \(h=d_Y(x,y)\ge\beta R/2\) there is a binary test with error at most \(e^{-c h^2/\sigma^2}\) at either mean. Here and below the tail constant \(c\) can be taken independent of \(\beta\) by increasing \(B\).

When \(\|A(x)-A(y)\|\ge c_*h\), with \(c_*\) a small absolute constant, use the bisector of the two shape means. Otherwise replace \(y\) by \(y_*\) and both equal-shape means by those with lengths changed along their rays to \(r'\). Their flat separation is at least \(h/2\) by the chord and arc comparison and \(\pi\)-Lipschitz dependence of flat lengths on the radii. Use the angular observation of the dimension theorem on their common complex lines. Its directional errors after projection are subgaussian on scale \(C\sigma\).

After the filtration projection the two cosets of lifts have separation at least \(h/3\). Use maximal \(\beta R/64\)-separated nets of their lifts. The count in each ball of radius \(2^{l+2}R\) is at most \(\exp(C2^l Q)\) by the disjoint translates argument in (15). A competitor at distance \(v\ge h/3\) from a true lift wins with probability at most \(C e^{-c v^2/\sigma^2}\), since a correct center is within \(\beta R/64\). Summing the tails in dyadic shells, starting at \(h/3\), gives error \(e^{-c' h^2/\sigma^2}\) by enlarging \(B\). Average over lattice boxes as in the dimension theorem and threshold the resulting test at \(1/2\), changing only absolute constants. Transfer back by (18), taking \(c_*\) sufficiently small. Again by (18) the estimate holds, with a smaller absolute exponent, at means within \(\kappa h\) of the respective centers for an absolute \(\kappa>0\).

\textbf{Small shifts.} There are absolute \(c_0,c_1>0\) such that if \(d_Y(x,y)=\delta\), both \(\delta,s\le c_0 R\), and \(T[2]\) at \(r(x)\) has no length in \([\delta/100,R)\), then some event \(L\) satisfies

\[    P_x(L)^{1/q}\ge c_1,\quad
    P_x(L)^{1/q}-P_y(L)^{1/q}\ge c_1\zeta,\qquad
    \zeta=\min(1,\delta/s).                                   \tag{20}\]

First consider an equal-shape pair \(x,y_*\) at distance between \(0.9\delta\) and \(1.1\delta\). Their phase difference \(\alpha\) has flat length in \([0.9\delta,2\delta]\). For a large absolute \(L_0\) put \(M=\max(1,\lceil L_0s/\delta\rceil)\), so \(M\delta\le\delta+L_0s\). In the gap projection at \(r(x)\) the length of \(M\alpha\) is at least \(0.8M\delta\). Indeed a shortest projected lift of \(\alpha\) remains shortest when multiplied by \(M\), by the systole bound if \(c_0\) is small.

Change both endpoints of this amplified shift to radii \(r'\). Its flat length is still at least \(0.7M\delta\). The reference torus has no order-two length in \([u,R/2)\) for \(u=\delta/100+2\pi\eta s\), by the Lipschitz estimate on all lengths. Apply the gap lemma again, now at \(S=R/2\), giving length at least \(0.6M\delta\) and at most \(3M\delta<R/100\). To discriminate the two phase shifts after this projection use \textbf{all} the lifts. The nearest competitor costs error at most \(C e^{-c M^2\delta^2/\sigma^2}\) and every other competitor is at distance at least \(R/32\). Their errors sum to at most \(C e^{-c R^2/\sigma^2}\) by (17) and the angular directional tail. This classifier is periodic. By (18) these bounds transfer back to the original amplified pair, which moves by at most \(\eta s\) at either end. With \(L_0\) large the two errors are below \(e^{-10q}\).

Translate this event along the consecutive shifts \(0,\alpha,\ldots,M\alpha\). More precisely take the \(q\)th roots of the probabilities of the fixed first-side event under these successive means, truncating each root from below at \(1/4\). Their total decrease is at least \(1/2\). One adjacent decrease is at least \(1/(2M)\). Translate the event back using equivariance of the law to obtain a root gap at least \(1/(2M)\) and first root at least \(1/4\) for \(x,y_*\). This proves (20) for equal shapes.

For the general pair with \(\delta\le L_0s\), replacing \(y\) by \(y_*\) when \(\|A(x)-A(y)\|\le c_*\delta\) loses at most \(C c_*\delta/s\) in roots by (18), which suffices for small \(c_*\). When \(\delta>L_0s\) the amplified comparison has \(M=1\) and exponent \(c\delta^2/\sigma^2\), so transfer it directly by (18) for such shape changes. If the shapes differ by more than \(c_*\delta\), use the shape Gaussian alone. Translate its mean difference an integer number \(\lceil L_0 s/\|A(x)-A(y)\|\rceil\) of times, test by the bisector, and telescope the truncated roots as before. This proves (20).

\subsection{Selecting and paying for the observations}\label{selecting-and-paying-for-the-observations}

Fix \(\beta\) small compared to the absolute \(\kappa\) above. Take \(D_0\) a large absolute constant such that \(1/D_0\) is sufficiently small compared to \(c_0,\kappa\beta\). Use \(t=\alpha_0\delta\) in the pair selection below, with \(\alpha_0\) a sufficiently small absolute constant. Put \(\epsilon=e^{-A_0q}\) with \(A_0\) large, and then take \(B\) large enough for all tests and error estimates. None of these constants depends on \(k,m,q\).

For \(\mu\in\mathcal X\) let \(M_\mu(v)\) denote the mass within distance \(v\) of any atom, using closed balls. Use quantile levels \((1+\epsilon)^{-j}>1/(2m)\), \(j\ge0\). At dyadic scale \(R\) call \(\mu\) active if either

\begin{itemize}
\tightlist
\item
  some such quantile radius is in \([\alpha_0 R,4D_0R]\), or
\item
  some order-two length is in \([R/100,4D_0R]\).
\end{itemize}

Allow a harmless enlargement of the second interval by absolute factors when counting scales. Define

\[  J_R(\mu)=1+\sum_{l\ge0}2^{-l}
                \log\frac{M_\mu(2^{l+8}R)}{M_\mu(\beta R/100)}.\]

For each active law at \(R\), choose the least dyadic \(Q\ge J_R(\mu)\) such that \textbf{every} atom \(x\) of \(\mu\) admits a reference list as in (19) at this budget. Such a \(Q\) exists by taking the actual radii. Write \(E_{R,Q}\) for the laws making this choice, and use weights

\[         w_{R,Q}(\mu)=(1-L\delta(\mu,E_{R,Q})/s)_+,
                  \quad s=R/(B\sqrt{1+Q/q}),\]

zero for empty sets. Here \(L\) is a fixed constant with \(1/L<\eta/4\). Use the observation

\[       R P_\mu^{1/q},\qquad
       P_\mu=w_{R,Q}(\mu)^q\int P_x\,d\mu(x).\]

Whenever \(w_{R,Q}(\mu)>0\) the distant-means test still applies to each atom of \(\mu\), allowing \(2\eta\) in (19). Indeed transfer from a nearby law in \(E_{R,Q}\) by the shortest coupling. For the same reason the number of scales with positive weight at \(\mu\) is

\[                  O(k+1+e^{A_0q}\log(2m)).\]

For quantiles use the \(2\)-Lipschitz estimate of the finite cloud proof. For an order-two length use the \(\pi\)-Lipschitz estimate between the radii of any two matched atoms, followed by (16) and the count of order-two scales there. Here \(B\) is large enough that \(s/L\) is negligible even compared with \(\alpha_0 R\). For any maximal \(\beta R\)-separated set of atoms in this law the count in a ball of radius \(2^{l+2}R\) is at most \(\exp(C2^l Q)\). Indeed, disjoint balls of radius \(\beta R/4\) about them fit within distance \(2^{l+4}R\) of any one center. The ratio of those ball masses is at most \(\exp(2^lQ)\) by transferring the balls to the nearby law and using \(J_R\).

To pay for \(Q\) at a positive weight, set

\[  J_R^+(\mu)=1+\sum_{l\ge0}2^{-l}
                 \log\frac{M_\mu(2^{l+9}R)}{M_\mu(\beta R/200)} .\]

Then for any atom \(x\) of \(\mu\),

\[             Q\le 2\max\{J_R^+(\mu),P_R(r(x))\}.              \tag{21}\]

Otherwise \(Q/2\) would suffice at the nearby law in \(E_{R,Q}\). Indeed its \(J_R\) is at most \(J_R^+(\mu)\). Each of its atoms is matched to one of \(\mu\) whose actual radii are an admissible reference for \(Q/2\), since the two lists differ by at most \(s/L\) and decreasing the budget increases \(s\). All tori in \(\mu\) give the same packing cost by the isometry hypothesis.

The logarithms in \(J_R^+\) telescope to \(O(\log m)\) over all dyadic scales by the finite cloud argument. Using (16), paying twice the largest dyadic budget at each scale and writing \(N=1+k+\log m\), we obtain

\[          \max_{w>0}Q\le C N,\qquad
          \sum_{R,Q:w>0}Q\le C e^{A_0q}N.\]

For each coordinate the Lipschitz cost between two laws is at most \(C_{B,L}\sqrt{1+Q/q}\) by (18), the weight derivative and the pointwise \(L_q\) norm over a shortest coupling. It is zero if both weights vanish. The \(L_q\) sum thus costs \(C\sqrt{1+N/q}\) by the finite cloud calculation. Include also the mean of \(A\) as a Euclidean coordinate via Gaussian projections, which costs at most \(\sqrt2\).

\subsection{Comparing a pair of laws}\label{comparing-a-pair-of-laws}

Fix a distinct pair, orienting it so \(b_0=M_\mu(t)\le M_\nu(t)\) where \(t=\alpha_0\delta\). Let \(r_0\) be the quantile radius in \(\mu\) at the smallest listed level strictly above \(b_0\), infinite if \(b_0=1\). Until that radius the mass is at most \((1+\epsilon)b_0\). Let \(r_1\) be the smallest order-two length at least \(\delta/100\) on its torus, infinite if absent. Write \(r_*=\min(r_0,r_1)\).

If \(r_*=\infty\), the torus at each atom of \(\mu\) has diameter below \(\delta/50\). The shape distance of any coupled pair is therefore at least \(\delta-\delta/50\) by moving the second endpoint onto the first shape fiber. Since \(b_0=1\) both supports lie within \(t\) of the respective endpoints, so the means of \(A\) suffice.

Otherwise take the largest dyadic \(R\le\delta\) if \(r_*\le2D_0\delta\), and the largest dyadic \(R\le r_*\) otherwise. In either case \(\mu\) is active and has weight one at its chosen \(Q\). If \(R\le\delta\) take a maximal \(\beta R\)-separated net of each support with positive weight. Every center of the first side faces every center of the other in the distant-means test. Accept a side if some center defeats all opposing centers, breaking indecision arbitrarily. Opposing centers cannot both win. Under a contributing atom, its own net provides a center within \(\beta R\). All opposing centers are at distance at least \(\delta\) from this center. The robust error bound and the net count above, summed in dyadic shells, give error at most \(e^{-10q}\). If the second weight is zero take the first side always. In either case the difference of the two roots of the accepted first-side masses is bounded below by a constant, so the scaled coordinate gives distance at least \(c\delta\).

It remains that \(R>D_0\delta\). The order-two gap required by (20) holds at each first-side atom. Also

\[                  M_\mu(v)\le(1+\epsilon)b_0\quad(v<R).       \tag{22}\]

Take maximal \(R/3\)-separated first-side centers \(x_i\) and a coupled partner \(y_i\) for each. We have \(1\le(1+\epsilon)\sum_i b_0\). In the full coupling the pairs with \(x'\in B(x_i,t)\) and \(y'\in B(y_i,t)\) have mass at least \((1-\epsilon)b_0\). Indeed the second ball has mass at least \(b_0\), its partners lie within \(2\delta+t<R/3\) of \(x_i\), and (22) bounds the mass missing the first ball.

Add competitors by taking a \textbf{common} maximal \(\beta R\)-separated net of positive-weight atoms of either law outside the union of the closed \(2\beta R\)-balls about the \(x_i\). Use all centers together. Let \(E_i\) be the event that \(x_i\) defeats every other center in the pairwise distant-means tests. These events are disjoint. On each of the preceding good pairs both observations lie in \(E_i\) except with probability at most \(C e^{-c_\beta B^2(Q+q)}\), by robustness, the net count and \(\delta<R/D_0\). Conversely if \(v=d_Y(x',x_i)>R/3\), each contributing mean of the pair has a center other than \(x_i\) within \(2\beta R\). The distance between those centers is at least \(v-\delta-2\beta R\). Thus the probability it lands in \(E_i\) is at most \(C e^{-c v^2/\sigma^2}\). Here the choices \(\beta\ll\kappa\) and \(1/D_0\ll\kappa\beta\) suffice.

We detail one point concerning (20). On good pairs the root bounds transfer to \(x',y'\) by (18) with loss \(C\alpha_0\delta/s\) when \(\delta/s\) is bounded. If \(\delta/s\) is large, there is instead a test at \(x_i,y_i\) with error \(e^{-c\delta^2/\sigma^2}\) on both sides. This is the bisector test if the shape difference is at least \(c_*\delta\) and the \(M=1\) comparison otherwise. Hence the root bounds transfer by the likelihood estimate (18) in this range too. More explicitly, fix a sufficiently large absolute cutoff for \(\delta/s\) and then take \(\alpha_0\) small in terms of it. In both ranges one event \(L_i\) has the bounds (20), with a possibly smaller absolute constant, for \textbf{all} good pairs at \(i\). The second weight is at most one and the first is one.

Write \(P=P_{x'}\), \(P'=w_{R,Q}(\nu)^q P_{y'}\). On good pairs the two root inequalities imply, with a sufficiently small absolute \(\lambda>0\),

\[   P(L_i)\ge c^q,\qquad
   P(L_i)-e^{\lambda q\zeta}P'(L_i)\ge c^q\zeta .\]

Indeed the second root is at most \(1-c\zeta\) times the first. For arbitrary coupled pairs and any event \(E\), the signed estimate used in the cloud proof gives

\[ |P(E)-e^{\lambda q\zeta}P'(E)|
       \le C_L q e^{\lambda q\zeta}\zeta
                         \sqrt{P(E)+P'(E)}.                   \tag{23}\]

The square-root distance of the unweighted laws is at most \(C\delta/\sigma\) by (18) at exponent two. Changing the weight costs at most \(qL\delta/(2s)\), and both distances are bounded by two. Factor the difference of squares and use \(e^z-1\le z e^z\).

Apply (23) to \(L_i\setminus E_i\) on good pairs and directly to \(L_i\cap E_i\) on the others. Among pairs with \(v\le R/3\) the latter have mass at most \(2\epsilon b_0\) by (22). The pairs in \(2^l R/3<v\le 2^{l+1}R/3\) have mass at most \((1+\epsilon)b_0 e^{2^l Q}\) by \(J_R(\mu)\) and (22). The error in the signed estimate after integration is therefore bounded by

\[       C_L b_0 q e^{\lambda q}\zeta
                 (e^{-A_0q}+C e^{-c_\beta B^2(Q+q)}).\]

Choosing \(A_0\) and then \(B\) large proves for \(D_i=L_i\cap E_i\)

\[       P_\mu(D_i)\ge c^q b_0,\qquad
       P_\mu(D_i)\ge e^{\lambda q\zeta}P_\nu(D_i).\]

Here the first estimate follows separately by subtracting the classification error from \(P(L_i)\) on the good pairs. In particular it loses no factor of \(\zeta\).

On this event the difference of roots has norm at least \(c b_0^{1/q}(1-e^{-\lambda\zeta})\). Sum the \(q\)th powers on the disjoint events and use \(R\zeta\ge\delta\). This proves the theorem. For \(q<2\) use the Hilbert estimate and Gaussian linear functionals.

\section{Counting alternatives at one scale}\label{sec:12}

\begin{statementblock}{Theorem}{orbifold}{Euclidean quotients}

Let \(\Gamma\) be a closed group of isometries of \(\mathbb R^d\), \(d\ge1\), with solvable identity component. For \(1\le q<\infty\) and \(p=\max\{2,q\}\),

\[        c_q(\mathbb R^d/\Gamma)
                \le C\sqrt{1+d/q}\,(\log(ed))^{1/p}.\]

\end{statementblock}

Remove continuous translations as above, retaining \(d\) as an upper bound on the remaining dimension. By the reduction to commuting motions, there is a closed abelian normal subgroup \(H\) of index \(m\le\exp(Cd\log(2d))\) acting on the invariant core by translations spanning the core and on the orthogonal complement by commuting orthogonal matrices. Complexify the entire complement and split it into simultaneous eigenspaces, grouping equal characters of \(H\). Treat even the trivial character as a block if it occurs. With \(a\) now the full core dimension, the number \(b\) of blocks is at most \(d-a\), so the phase torus has dimension \(k\le a+b\le d\). The original quotient by \(H\) embeds isometrically into the complexified quotient by the same group.

Every element of \(\Gamma\) acts on the core by an affine isometry and on the complexified complement by a unitary map permuting these blocks by normality of \(H\). In particular the open set where every block has positive radius is invariant. Its intersection with the original real space is dense, since the kernel of each block projection on the real form is a proper real subspace. Conjugation on the parameter group is the core linear part and the block permutation, and sends \(H\) onto itself. It thus identifies the two weighted flat tori isometrically, including all lengths of order-two points.

In the quotient by \(H\) take uniform laws on the orbits of the remaining finite group. They have at most \(m\) atoms, identical ball masses at all their centers within each orbit, and the required phase isometries. A common uniform group element applied to a nearest pair gives a minimum-distance coupling. The minimum support distance is exactly the original quotient distance.

\subsection{One scale costs at most the dimension}\label{one-scale-costs-at-most-the-dimension}

For \(q\ge2\) use the map of the combined theorem on these laws. Its proof charges \(\log m\) in total for the finite alternatives. At a single scale the dimension gives a better bound. In the quotient by \(H\) a ball of radius \(u\) contains at most \((1+2u/v)^d\) points at mutual distances greater than \(v>0\) on the original real locus. Lift each point next to a common representative of the center. The lifts in the real ball are still separated, so the result follows by comparing volumes. Here the center is itself a real atom and closest lifts exist by closedness of the group of Euclidean motions.

Take a maximal such set among the atoms in the ball. The \(v\)-balls about them cover these atoms and all have the same mass. Hence for \(u\ge v\),

\[       \log\frac{M_\mu(u)}{M_\mu(v)}
                      \le d\log(1+2u/v).\]

The same proof bounds the logarithm of the ratio of lattice counts in (15) by \(k\log(1+2u/v)\) at radii \(u,v\), using translation by a lattice point. In both (15) and \(J_R^+\) we have \(u/v\le C_\beta 2^l\). Summing with weights \(2^{-l}\) in (21) therefore bounds every positive budget by \(Cd\). This estimate is made before adding any auxiliary shape coordinates.

Put \(L=\log(ed)\). The total budget bound following (21) now gives, at each law,

\[    \sum_{R,Q:w>0}Q^{q/2}
       \le (Cd)^{q/2-1}\sum_{R,Q:w>0}Q
       \le C^q d^{q/2}L .\]

The number of positive weights is at most \(C^q dL\) since \(Q\ge1\). Thus the \(q\)-sum of the block Lipschitz bounds at the two endpoints costs at most \(C L^{1/q}(d^{1/q}+\sqrt{d/q})\). If \(d\le q\) then \(d^{1/q}\le q^{1/q}\le2\). Otherwise \(d^{1/q}\le q^{1/q}\sqrt{d/q}\). This proves the bound by the unchanged separation argument and continuity. For \(q<2\) use the Hilbert case and Gaussian projections.

Flat tori therefore give the matching worst order whenever \(q\ge\max\{2,\log\log(ed)\}\). At \(q=2\) the factor \(\sqrt{\log(ed)}\) remains open.

\section{A Euclidean target for complete flat orbifolds}\label{sec:13}

\begin{statementblock}{Theorem}{finite}{Polynomial distortion in Euclidean space}

For \(d\ge1\) there is an \(N(d)\le C(1+d)^C\) such that for every closed group of Euclidean isometries \(\Gamma\) in dimension \(d\) with solvable identity component, the quotient \(\mathbb R^d/\Gamma\) embeds into \(\mathbb R^{N(d)}\) with distortion at most

\[                       C\sqrt{d\log(2d)}.\]

The same upper bound holds for quotients of the round \(d\)-sphere by closed orthogonal groups with solvable identity component.

\end{statementblock}

Indeed chordal and geodesic distances differ by a factor of at most \(\pi/2\), also after taking minima over representatives. Restrict the Euclidean theorem in dimension \(d+1\).

These quotients cover all complete connected flat and elliptic orbifolds. By \href{https://web.math.ucsb.edu/~cooper/37.pdf\#page=41}{Cooper, Hodgson and Kerckhoff, Theorem 2.26}, completeness gives a global discrete quotient when the model is simply connected. This applies to Euclidean space and, for \(d\ge2\), to the round sphere. The spherical isometry group is compact, so its discrete subgroup is finite. In dimension one the spherical model is locally Euclidean.

\href{https://arxiv.org/pdf/1507.08211\#page=9}{Eriksson-Bique, Theorem 1.5 and page 9} obtains a finite target for complete flat and elliptic orbifolds and suggests polynomial growth of the distortion. This proves that prediction and gives polynomial dimension as well.

In fact the following bounds hold in finite-dimensional \(\ell_q\) for \(1\le q<\infty\).

\begin{itemize}
\tightlist
\item
  For finite orthogonal groups of order \(m\) in dimension \(d\), distortion \(C\sqrt{1+(\log m)/q}\) suffices in dimension bounded in terms of \(d,m,q\).
\item
  For the abelian Euclidean actions in the dimension theorem, distortion \(C\sqrt{1+d/q}\) suffices in dimension bounded in terms of \(d,q\).
\item
  For closed groups with solvable identity component, dimension bounded in terms of \(d,q\) suffices for distortion \(C\sqrt{1+d/q}\,(\log(ed))^{1/\max\{2,q\}}\). For connected solvable groups the abelian bound applies.
\end{itemize}

For \(1\le q\le2\) the dimension is polynomial in \(d+\log m\) in the first case and in \(d\) in the other two.

The construction uses a finite list of local measurements in each ball at each scale. A coarse observation may need to detect an arbitrarily small displacement. To preserve it we approximate both the observation and its derivatives. Then we reuse coordinates across balls and scales. Only balls close enough to affect the same distance estimate must use different coordinates.

\subsection{A local approximation criterion}\label{a-local-approximation-criterion}

Let \(X\) be a subset of a metric quotient of \(\mathbb R^D\) by isometries, with distances attained by representatives. Write \([z]\) for the quotient map. Balls of radius \(r\) have nets of mesh \(\alpha r\) and cardinality at most \((1+2/\alpha)^D\). Indeed a separated set lifts into one Euclidean ball by aligning with its center and separation survives the lift. The same volume argument bounds the overlap of fixed enlargements of balls about separated centers.

Fix \(2\le q<\infty\) and a constant \(L\ge2\). Consider a map given by an \(\ell_q\) sum of blocks

\[                   R w_b(x) F_b(x),\quad b=(R,i),\]

where \(R\) ranges over dyadic scales, with at most \(L\) choices of \(i\) per scale. Impose these conditions.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Each \(w_b\) takes values in \([0,1]\) and is \(L/R\)-Lipschitz. At most \(L\) weights are positive at any point. There is a common list of at most \(e^L\) nonnegative \(L\)-Lipschitz functions on \(X\) such that \(w_b(x)>0\) requires some function on this list to take a value in \([R/L,LR]\) at \(x\).
\item
  The \(F_b\) are unit vectors in real \(L_q\) spaces depending on \(b\). They extend to unit vectors on the full quotient. Their lifts \(f_b(z)=F_b([z])\) have continuous derivatives satisfying, in operator norm,
\end{enumerate}

\[      \|Df_b\|\le L/R,\qquad
      \|Df_b(z)-Df_b(z')\|\le (L/R^2)\|z-z'\| .\]

In particular the number of nonzero blocks at any point is bounded in terms of \(L\). We use the uncentered map \(U\). Subtracting a fixed value would preserve all distances.

\textbf{Lemma.} For every \(0<\epsilon<1\) there is a map \(V\) into \(\ell_q^N\), with \(N\) bounded in terms of \(D,L,q,\epsilon\) alone, such that for all \(x,y\in X\),

\[ \left|\,\|V(x)-V(y)\|_q-\|U(x)-U(y)\|_q\,\right|
                                   \le \epsilon d_X(x,y).\]

For \(q=2\) we can take \(N\) polynomial in \(p=2+D+L+1/\epsilon\).

\subsection{Approximating a list of vectors}\label{approximating-a-list-of-vectors}

We first record how to approximate finitely many vectors \(u_1,\ldots,u_h\) of norm at most \(L\) in \(L_q\) to accuracy \(\eta>0\). There is a linear contraction \(P\) into a subspace isometric to a finite \(\ell_q\) with \(\|(I-P)u_i\|_q\le\eta\) and dimension bounded in terms of \(h,L,q,\eta\). Put \(H=(\sum_i|u_i|^q)^{1/q}\) and ignore \(\{H=0\}\), setting the output there to zero. Partition \(\{H>0\}\) by cells of diameter at most \(\eta/(L h^{1/q})\) on the unit sphere of \(\ell_q^h\) according to the direction \((u_i/H)_i\). A finite cover and tie breaking suffice. On each cell take \(Pv\) to be \(H\) times the average of \(v/H\) in the measure with density \(H^q\), omitting null cells. This is contractive by Jensen. The error follows from \(\|H\|_q\le Lh^{1/q}\), and the normalized restrictions of \(H\) are disjoint unit vectors.

\subsection{Few overlapping neighborhoods}\label{few-overlapping-neighborhoods}

For each scale take a maximal \(AR\)-separated net in \(X\). We construct a nonnegative unit \(\ell_q\) vector \(\chi_R(x)\) indexed by centers \(c\), supported within \(2AR\) of \(x\), with at most \(h=4(D+1)\) positive entries and Lipschitz constant at most \(\eta/R\). Here \(0<\eta<1\) will be chosen below, and \(\log A=O(D+1+\log(1/\eta))\).

Rescale so \(AR=1\). Give each center an independent uniform offset in \([0,1/4]\). Add it to the distance from that center, getting \(u_c(x)\), and put \(u=\min_c u_c\). We can arrange that at every point fewer than \(h\) scores are strictly below \(u+\rho\) for \(\rho=\exp(-C(D+1))\).

Indeed test on a maximal \(\rho\)-separated net. At a test point forbid \(h\) centers within distance two having scores of spread less than \(3\rho\). There are at most \(5^D\) candidates, so the probability is at most \(5^{Dh}(24\rho)^{h-1}\) by conditioning on the first offset of a specified tuple. Events are independent outside the dependency graph joining test points within distance four. Its maximum degree is at most \((1+8/\rho)^D\). The symmetric Lovász local lemma applies for a sufficiently large absolute \(C\), since \(h-1>D\). Indeed with degree bound \(b\ge1\) it suffices that each probability is at most \(x(1-x)^b\) for \(x=1/(b+1)\). Inductively conditioning on avoidance of any other events keeps the probability at most \(x\), by first conditioning on nonneighbors and then dividing by at least \((1-x)^b\) for the neighbors. This gives positive avoidance probability on each finite set. Use compactness of the offset product, since the forbidden sets are open. A point with \(h\) scores strictly below \(u+\rho\) would violate the condition at a nearest test point, since \(u\le5/4\).

Normalize \(((u+\rho-u_c)_+)_c\) in \(\ell_q\). Its norm before normalization is at least \(\rho\). Undoing the rescaling gives Lipschitz constant at most \(4(2h)^{1/q}/(\rho AR)\), so \(A=8h/(\rho\eta)\) suffices.

\subsection{Localizing values and derivatives}\label{localizing-values-and-derivatives}

Replace each block by all its products with the entries of \(\chi_R\), initially in separate summands. On a pair at distance \(\delta\), its new block distance differs from the old one by at most \(\eta\delta\). Indeed if the second partition vector were the first one the distance would be unchanged. The change from restoring it is bounded by \(R\|\chi_R(x)-\chi_R(y)\|_q\). Only a bounded number of blocks occur at either endpoint.

Hereafter use \(\eta=\epsilon/(100Lh)\), so that this loss is at most \(\epsilon\delta/10\). We replace each triple \((b,c)\) by finitely many coordinates, preserving its distance up to additive error \(\eta\delta\) and keeping its norm at most \(2R\). Put \(a=w_b\chi_{R,c}\), with Lipschitz constant at most \((L+1)/R\). About a lift \(z\) of \(c\) rescale the observation to \(f(u)=f_b(z+Ru)\). Both its derivative and the Lipschitz constant of its derivative are bounded by \(L\). Use the following compact set of vectors.

\[ \mathcal K=\left\{
 s f(u)+v\int_0^1 Df(u+\lambda t e)e\,d\lambda
 \right\},\]

where \(\|u\|\le2A\), \(\|e\|=1\), \(0\le t\le4A\), \(|s|\le L+1\) and \(|v|\le1\). We may assume \(D\ge1\). This includes the needed values of \(F_b\) and every difference of \(R a F_b\) divided by the distance \(\delta>0\) of the pair. Indeed, align a positive endpoint with the center, then align the other to the first. When both weights are positive take \(t=\delta/R\) and integrate along the segment. Its interior can leave \(X\), which is why we used the full ambient lift. The coefficient of the first value is the weight difference times \(R/\delta\) and \(v\) is minus the second weight for the segment directed from first to second. When only one weight is positive use \(v=0\).

The vectors have norm at most \(2L+1\). A net of mesh \(\xi\in(0,1)\) has size at most \((C A L/\xi)^{C D}\) by taking nets of the parameters. Indeed changing \(e\) costs at most \(L(1+4A)\) times its change, and all other Lipschitz constants are at most \(C(L+1)^2\). Apply the finite list construction with norm bound \(2L+1\) to an \(\eta/8\)-net with accuracy \(\eta/8\). The resulting linear contraction changes every norm in \(\mathcal K\) by at most \(3\eta/8\). Applying it to the values in the triple achieves the claimed additive distance error by linearity.

For \(q=2\) use orthogonal projection onto the span of this net, of dimension \(n\le(C A L/\eta)^{CD}\). We can further compress this span to polynomial dimension. Use a matrix with \(M\) rows of independent \(N(0,1/M)\) entries. For a fixed vector the probability of relative norm error above \(u\in(0,1)\) is at most \(2e^{-cMu^2}\) by the chi-square tail. Its operator norm is at most \(2\sqrt n\) with probability at least \(3/4\) by the expected squared Frobenius norm. On a finer net of \(\mathcal K\) of mesh \(\eta/(32\sqrt n)\) require relative norm error at most \(\eta/(16L)\) on the projected vectors. The logarithm of this net size is polynomial in \(p\), since \(\log A\) and \(\log n\) are. The union bound gives both properties simultaneously for some \(M\) polynomial in \(p\). By the operator bound, the total norm error on \(\mathcal K\), including the projection, is less than \(\eta\). Choose such a map separately for each triple. At most \(2Lh\) triples occur on a pair, so the total additional error is at most \(\epsilon\delta/10\) in separate summands.

\subsection{Reusing the coordinates}\label{reusing-the-coordinates}

Discard triples with empty positive set. For a parameter \(K>1\), declare triples of scales \(R,S\) adjacent if their positive sets have points at distance at most \(K\min(R,S)\) from each other. Each triple at scale \(R\) has a bounded number of neighbors of scales \(S\ge R\), with the bound now allowed to depend also on \(A,K\).

Indeed fix its center \(c\). Such a neighbor is positive somewhere within \((2A+K)R\) of \(c\). If \(S\ge 2L^2(2A+K)R\), one of the listed functions at \(c\) must lie in \([S/(2L),2LS]\) by Lipschitz continuity. This allows only boundedly many dyadic \(S\). There are also boundedly many intermediate scales. At each possible \(S\) the centers lie within \((4A+K)S\) of \(c\) and form an \(AS\)-separated set before multiplicity, which is at most \(L\). This proves the bound. Its logarithm is polynomial in \(p\) for \(K\) polynomial in \(p\). Indeed there are at most \(C e^L\log(2L)+C\log(2L^2(2A+K))\) possible scales and at most \(L(1+2(4A+K)/A)^D\) triples at each.

Color with one more color than this bound. Every finite subgraph can be colored greedily in decreasing order of scale. There are countably many triples by separability. A diagonal subsequence of colorings of increasing finite subgraphs gives a coloring of all triples.

Identify each projected range isometrically with a subset of the same \(\ell_q^{N_0}\) by padding with zeros, using the uniform dimension bound. Sum the vectors of each color in one copy of this space. Take the \(\ell_q\) sum over colors to obtain \(V_0\). For a pair at distance \(\delta>0\) temporarily leave out scales below \(\delta/K\). All remaining triples positive at either point have distinct colors, so the distance in these scales is unchanged by summing. At each endpoint the omitted terms have sum of norms at most \(2Lh\delta/K\), since at most \(Lh\) triples are positive and each has norm at most \(2R\). This holds before and after summing by color. Take \(K=100Lh/\epsilon\) so the total distance error, including the two earlier steps, is at most \(\epsilon\delta/2\). This proves the finite-dimensional assertion.

For \(q=2\) let \(J\) be the number of colors. Each difference of \(V_0\) is supported in at most \(2Lh\) color blocks. The logarithm of the number of possible supports is at most \(2Lh\log(1+J)\) after rounding \(L\) up to an integer. Each corresponding subspace has dimension at most \(2LhN_0\), polynomial in \(p\). The same Gaussian tail and a union bound on \(1/4\)-nets of their unit spheres give a single linear map to polynomial dimension preserving all these norms to relative error \(\epsilon/(100L^2)\). Indeed apply the tail at one eighth this tolerance to nets of size at most \(9^{2LhN_0}\). The supremum of the absolute error in squared norm on a unit sphere is at most twice the supremum on its net, by the operator norm of the associated symmetric form. Finally \(U\) has Lipschitz constant at most \(4L^2\) by the product rule and the count of active blocks. The last compression therefore costs at most \(\epsilon\delta/2\). This proves the lemma.

\subsection{Why the Gaussian observations qualify}\label{why-the-gaussian-observations-qualify}

Fix a measurable observation of a Gaussian of mean \(z\) in \(\mathbb R^D\) and standard deviation \(\sigma\) in each direction. The observation may use additional independent randomness. Let \(p_z\) denote its density relative to the law at mean zero. Then \(f(z)=p_z^{1/q}\) has norm one and

\[        \|Df\|\le C_q/\sigma,\qquad
        \|D^2 f\|\le C_q/\sigma^2 .\]

For a unit vector \(v\) write \(S=\langle Z-z,v\rangle/\sigma^2\) for the score of the Gaussian sample \(Z\), and \(E_z\) for expectation at this mean conditional on the observation. Differentiating gives

\[ \begin{aligned}
 D_v f &= q^{-1} f E_z S,\\
 D_v^2 f &= f\left[q^{-1}E_z(S^2-\sigma^{-2})
           + q^{-1}(q^{-1}-1)(E_z S)^2\right].
 \end{aligned}\]

Indeed \(p_z\) is the conditional expectation at mean zero of \(\exp((\langle Z,z\rangle-\|z\|^2/2)/\sigma^2)\). On compact mean sets this likelihood and its first two derivatives are bounded by \(C e^{C\|Z\|}\), and the likelihood is bounded below by \(C^{-1}e^{-C\|Z\|}\). Thus one can differentiate under conditional integration. The reciprocal of the conditional mean likelihood is bounded by the conditional mean reciprocal, by Jensen. These bounds have moments of every finite order, so dominated convergence also justifies both derivatives in \(L_q\). Conditional Jensen and the Gaussian moments of \(S\) give the displayed norm bounds, using polarization for mixed derivatives. Changing the dominating measure does not change distances or derivative norms for equivalent measures.

In the abelian construction use the orbit of the perturbed point as the observation. A Euclidean summand split off beforehand can be treated separately. At fixed \(q\) the admissible dyadic noise labels are bounded in number in terms of \(d,q\) by the packing estimate. The ratio \(R/\sigma\) and the Lipschitz constant of each weight times \(R\) have the same uniform control. It remains to verify the finite list condition, including at zero radii.

List the lengths of the points of order dividing two in the fixed parameter torus. There are \(2^k\) of them in torus dimension \(k\). On positive block radii they are \(\pi\)-Lipschitz in the radii by the arc comparison, hence on the orbit quotient. Extend these functions continuously to zero radii. Positive weights require a listed length in \([R/2,3R]\), also on the boundary by continuity. The weight formula itself extends by distance to the original active set. Thus the uncentered observation sum is defined there and coincides with the continuous extension, since the same uniform bound on the number of positive blocks and on each Lipschitz constant persists. The additional matrix coordinates lie in finite-dimensional Hilbert space.

For a finite orthogonal group of order \(m\), take all orbit measures with the uniform law, with mass threshold \(1/m\) in the cloud construction. The formulas for weights and tests apply to this entire family at once. They involve distances to sets of marks, finite sums inside an orbit and pairwise comparisons. In particular a group element preserves the family of active marks at each label and is an isometry on the marks. Hence all weights are constant on each orbit and the weight on the quotient is \(4096/R\)-Lipschitz by aligning nearest representatives. The observation is to apply a uniform group element to the perturbed point. Its law is the required Gaussian mixture even at a point with nontrivial stabilizer. The noise labels and ratios \(R/\sigma\) are bounded in terms of \(m,q\) by (4) of the cloud construction.

Use as the list the order statistics of \((\|z-gz\|)_{g\in G}\). Changing representatives permutes these numbers, each order statistic is \(2\)-Lipschitz by alignment, and every positive quantile radius of the orbit measure is on the list. The positive-weight condition in the cloud proof gives the required comparison with \(R\).

At \(q=2\) the positive budget sums in these two applications are \(O(1+d)\) and \(O(1+\log m)\) respectively. Thus the number of positive blocks, the number of dyadic labels per scale and all normalized Lipschitz and derivative bounds are polynomial in \(1+d+\log m\), taking \(m=1\) for the abelian estimate. The lists have at most \(2^d\) or \(m\) entries. In the abelian estimate the extra matrix coordinate has dimension \(O(d^2)\), and in the finite group estimate the barycenter has dimension \(d\).

\subsection{Keeping the shape coordinate smooth}\label{keeping-the-shape-coordinate-smooth}

For the groups of the orbifold theorem a new difficulty is that \(A(z)\) need not be differentiable at a vanishing block. Use the graph of \(A\) in the product of the complexified model of the orbifold theorem with the Euclidean space of Hermitian matrix tuples. This ambient space has dimension \(O(d^2)\). The action extends to the matrices by block permutation and unitary conjugation. It is orthogonal there and the normal abelian subgroup \(H\) acts trivially on the matrices. Equivariance and the Lipschitz bound on \(A\) put the graph quotient distance between the original distance and \(\sqrt3\) times that distance.

On the whole product add isotropic Gaussian noise to both entries of \((z,M)\), apply a uniform coset representative of \(\Gamma/H\), then observe the \(H\)-orbit. Normality and isotropy make this law independent of all representative choices. On the graph \(M=A(z)\) this is exactly the mixture in the combined theorem. The root is smooth on the ambient space by the calculation above. The weights and the sparse partition are needed only on the graph.

Take the sorted lists of order-two lengths and of distances in the \(H\)-quotient from the point to its \(m\) translates, with repetitions. Both are invariant on the final quotient. Their entries are Lipschitz with constants at most \(\pi\) and two by alignment and sorting. The activation and transfer estimates for the combined theorem give the required list condition. It suffices to apply the approximation lemma on the positive-radius graph and extend the resulting embedding by continuity. At \(q=2\) the sum of positive budgets is \(O(1+d\log(2d))\) and the list size at most \(2^d+m\). The normalized derivative and weight bounds are polynomial in \(d\), and \(\log m=O(d\log(2d))\). The remaining mean shape coordinate has dimension \(O(d^2)\). Restrict to the real form as in the orbifold theorem.

Any separate Euclidean coordinates are already finite in number. At \(q=2\) retain them unchanged. To realize a Euclidean space of a given dimension in a finite \(\ell_q\) with arbitrarily small distortion, first take the isometric map by normalized Gaussian linear functionals. Apply the finite list approximation to the images of a basis, using the triangle inequality to control all unit vectors. That argument works for \(q\ge1\). Combining the resulting coordinates with the lemma, with error smaller than one tenth the lower Lipschitz bound of the original map, proves the abelian, finite and general assertions for \(q\ge2\). For \(q<2\) use the case \(q=2\) and this finite approximation of a Euclidean space. The change in the stated distortion estimates is bounded by an absolute factor.

For completeness the polynomial target dimension also holds throughout \(1\le q\le2\). An \(n\)-dimensional Euclidean space embeds with absolute distortion into \(\ell_q^{Cn}\) simultaneously for these exponents. Use \(Cn\) independent standard Gaussian rows with normalized counting measure. On a sufficiently fine constant net of the unit sphere, the normalized \(\ell_2\) norm is at most two and at least one quarter of the entries have absolute value at least \(1/2\), by the chi-square and binomial tails and a union bound for large \(C\). The upper bound extends with factor at most \(3/2\) to the whole sphere. Thus the normalized \(\ell_1\) norm stays bounded below by a positive absolute constant by taking mesh \(1/100\). All the intermediate norms lie between the two.

\section{Bounding the index in a finite linear group}\label{sec:14}

Fix an integer \(r\ge4\). Say that the alternating composition factors of a finite group have degree at most \(r\) if none is isomorphic to \(A_j\) with \(j>r\). The condition passes to normal subgroups and quotients by the composition series theorem. It need not pass to arbitrary subgroups.

\textbf{Lemma.} A finite \(G\le U(d)\) with this condition has an abelian normal subgroup of index at most \(\exp(Cd\log r)\). If \(G\) is conjugate to a subgroup of \(\mathrm{GL}_d(\mathbb Z)\), its whole order is at most \(\exp(Cd\log r)\).

Split the representation orthogonally into irreducibles. Inside each choose a transitive decomposition into permuted orthogonal blocks with minimal block dimension, allowing one block. The stabilizer on a block is primitive, since any finer system there could be transported to all blocks. It is irreducible by the same argument applied to a proper invariant subspace. This uses the unitary convention for primitivity. Even a direct system not assumed orthogonal would be orthogonal: the sum of the restricted inner products declaring the blocks orthogonal is invariant, and irreducibility makes it proportional to the original inner product.

Let \(N\) be the kernel of the block permutation. By \href{https://www.renyi.hu/~maroti/primitive.pdf\#page=4}{Maroti, Corollary 1.5}, a permutation image of degree \(b\) has order at most \((r!)^{(b-1)/(r-1)}\). Thus \(\log [G:N]\lesssim d\log r\). On a block of dimension \(t\) let \(P\) be the image of its stabilizer and \(J\) the image of \(N\). Then \(J\) is normal in \(P\) and satisfies the composition factor condition, even if \(P\) does not.

We bound the projective order of \(J\) by \(\exp(Ct\log r)\). The general bound \(\exp(Ct\log(2t))\) follows from \href{https://doi.org/10.1515/jgt.2007.032}{Collins\textquotesingle s Jordan theorem} applied to \(P\), since all abelian normal subgroups are scalar by primitivity and simultaneous eigenspaces. This suffices for bounded \(t\) or \(t\le r^2\).

For large \(t>r^2\), either \(P\) has projective order at most \(\exp(t/\log t)\) or it contains a normal \(A_j\) with \(j\gtrsim t/\log^4t\), by \href{https://arxiv.org/pdf/1802.01904\#page=17}{Green, Proposition 4.2}. For sufficiently large \(t\) we have \(j>r\), \(j\ge16\) and \(t<j(j-3)/2\). The intersection of \(J\) with \(A_j\) is trivial: otherwise the simple group \(A_j\) would be a normal subgroup of \(J\). Hence \(J\) centralizes \(A_j\) since both are normal in \(P\).

The subspace fixed by \(A_j\) is zero by irreducibility of \(P\). By \href{https://arxiv.org/pdf/1802.01904\#page=33}{Green, Proposition A.6} the block is therefore \(h=t/(j-1)=O(\log^4 t)\) copies of the standard representation of \(A_j\). Schur\textquotesingle s lemma identifies the unitary centralizer with \(U(h)\) acting on the multiplicity space. An arbitrary finite subgroup of \(U(h)\) can contain nonscalar diagonal matrices of unbounded order. We use the action of the full stabilizer on the multiplicity space.

Conjugation on \(A_j\) has image in \(S_j\) and contains its inner automorphism group. Each such automorphism is realized by a permutation on the standard representation. Dividing an element of \(P\) by this chosen permutation on the first tensor factor gives an operator on the multiplicity space. The permutations are a representation of the automorphism group, so the multiplicity operators form a finite group \(P'\le U(h)\), an image of \(P\). It is primitive, since a permuted decomposition would tensor with the standard representation to split the original block. The general projective bound on \(P'\) costs \(O(h\log(2h))=O(t)\) in the logarithm. Elements of \(J\) act only by this second factor, as needed.

The kernel in \(N\) of the product of all these projective actions is scalar on each block. It is abelian and normal in \(G\) because \(G\) permutes blocks. Summing the costs proves the index estimate.

For the integral assertion take this abelian subgroup \(B\). The characters present in its complexification occur in full Galois orbits, by the rational matrices. A character of order \(l\) has \(\varphi(l)\) distinct conjugates by cyclotomic Galois theory, all with the same kernel. The map given by one character per orbit is faithful. Thus \(\log|B|\le\sum\log l\lesssim\sum\varphi(l)\le d\) where the sums run over orbits. Indeed \(\varphi(l)^2\ge l/2\) by multiplying the prime power inequalities. This proves the lemma.

\section{A sharper bound for disconnected actions}\label{sec:15}

\begin{statementblock}{Theorem}{factor}{Bounded alternating degrees}

Let \(\Gamma\) be a closed group of Euclidean motions in dimension \(d\) with solvable identity component. Suppose every finite continuous quotient has alternating composition factors of degree at most \(r\) for some integer \(r\ge4\). Then

\[ c_q(\mathbb R^d/\Gamma)\lesssim
          \sqrt{1+(d\log r)/q}\qquad(1\le q<\infty).\]

At \(q=2\) the target dimension can be polynomial in \(d\) with absolute constants. For \textbf{all solvable groups}, including disconnected groups and discrete groups with rotations, take \(r=4\). This gives the sharp worst order \(\sqrt{1+d/q}\) by the circle witness in the reduction. For orthogonal actions the upper bound also holds on the round sphere up to the absolute comparison of chords and arcs.

\end{statementblock}

Here are the index costs in the reduction. Removing continuous translation directions takes continuous images and preserves the hypothesis. The point group of the discrete core is a finite continuous image preserving a full lattice, so the integral assertion applies in a lattice basis (unitarize by averaging). The permutation of the character spaces of the identity component is another finite continuous image. Its order is at most \(\exp(Cd\log r)\) by Maroti\textquotesingle s bound. The common kernel therefore acts by translations on the core at that same index cost.

Let \(K\) be the compact closure of the linear parts, \(T=K^0\) its torus, and \(F\) the finite supplement from the reduction, \(K=TF\). The finite group \(K/T\) is a continuous quotient of the motion group by density. Since \(F\) maps onto it with abelian kernel \(F\cap T\), the composition factor hypothesis holds for \(F\). Use the lemma on \(F\) and intersect the resulting abelian normal subgroup with the kernel on the at most \(d\) character spaces of \(T\). The latter permutation costs at most \(\exp(Cd\log r)\) again. The product with \(T\) is abelian and normal in \(K\). Pulling back and intersecting with the core kernel gives the normal commuting subgroup of the reduction, now with log index \(O(d\log r)\).

The coset observations in the combined theorem have at most this index many atoms and phase dimension at most \(d\). This gives the displayed estimate. Use the smaller of this index bound and the original \(\exp(O(d\log(2d)))\) bound, so the positive budgets and logarithms of the list lengths stay polynomial in \(d\). The finite target proof at two approximates the combined map with a fixed fraction of its lower bound and preserves the improved upper estimate.

A single large alternating factor already shows why the index argument can overcharge. On the standard representation of \(A_n\) its squared bound still carries a factor \(\log n\). We next replace counting permutations by predicting a single entry and then show how to retain parity.

\section{How much does one point reveal?}\label{sec:16}

On lists of \(n\) points in \(\mathbb R^k\), minimum Euclidean distance over permutations is \(\sqrt n\) times quadratic Wasserstein distance of the empirical probabilities.

Use \(n\) sufficiently large, \(1\le k\le\alpha\log n\) for a small absolute \(\alpha\), and put \(b^2=\alpha\log n/k\ge1\). A list \(x\) can have fixed classes. A prediction may use the class of the point, with the same rule throughout a class. For a positive scale \(s\), let

\[ V_s(x)^2=ns^2+\inf_u\sum_i
 \mathbb E|x_i-u(x_i+sG)|^2,\quad |u(w)-w|\le 4s\sqrt k,\]

where \(G\) is standard Gaussian in \(\mathbb R^k\). The class index on \(u\) is implicit. Set

\[ W_s(x)=\sup_{j\ge0}4^{-j}V_{2^js}(x).\]

The supremum needs only \(2^j\le 2\sqrt{1+k}\) by the trivial bounds on \(V\). Conditional means projected onto the allowed ball achieve the infimum. In particular \(\sqrt n s\le W_s(x)\le\sqrt{n(1+k)}s\). Three facts will be useful.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  On any interval of \(O(\log n)\) dyadic scales, \(\sum_s W_s(x)^2/s^2\lesssim n\log n\).
\item
  \(W_{2s}\le C W_s\). The constant is absolute.
\item
  The Lipschitz constant on ordered lists is \(O(\sqrt k)\).
\end{enumerate}

For the first fact, take \(X\) uniform among the entries of a class and \(Y=X+\sqrt t G\). Write \(m(t)=\mathbb E|X-\mathbb E[X\mid Y]|^2\). The function is increasing by adding noise. For completeness, the density \(p\) of \(Y\) satisfies \(\partial_t p=\Delta p/2\) and \(t\nabla\log p(Y)=\mathbb E[X-Y\mid Y]\). Integration by parts in the entropy of the finite Gaussian mixture gives

\[ \frac d{dt}\big(h(Y)-h(\sqrt t G)\big)
 =\tfrac12\mathbb E|\nabla\log p(Y)|^2-k/(2t)
 =-m(t)/(2t^2).\]

All derivatives have Gaussian tails on compact time intervals. The difference of differential entropies is between zero and \(\log n\) by the finite mixture formula. Integrate from \(s^2\) to \(4s^2\) and sum. Clipping the posterior mean adds at most \(s^2\mathbb E (|G|-4\sqrt k)_+^2\le Cs^2\) by conditional Jensen. Average over classes and multiply by \(n\).

This gives the estimate for \(V\). For \(W\), bound the squared supremum by the sum and use \(\sum_{j\ge0}4^{-j}<\infty\) after dividing by \(s^2\). The second fact holds with \(C=4\) by construction.

For the third, hold the prediction rule fixed. Differentiate a summand of the risk in a velocity \(v_i\) at fixed observation, including the Gaussian density. With \(e_i=x_i-u(x_i+sG)\), this gives

\[ 2\mathbb E\langle e_i,v_i\rangle+
 \mathbb E |e_i|^2\langle G,v_i\rangle/s .\]

Use \(|e_i|\le s(|G|+4\sqrt k)\) on one factor in the last term. Cauchy-Schwarz and Gaussian fourth moments bound the derivative by \(C\sqrt k |v_i|(\mathbb E|e_i|^2)^{1/2}\). Sum and take the square root of the total cost. Infima and the weighted supremum preserve the resulting Lipschitz bound.

\section{Testing a matching after shuffling}\label{sec:17}

Let \(D\) now minimize over reorderings within classes. Add independent Gaussian noise of standard deviation \(\sigma=bs\) in every coordinate and shuffle within classes. Let \(F_s\) be the square root density of this observation. We claim

\[ D\ge C_0 V_s(y)\quad\Longrightarrow\quad
 \|F_s(x)-F_s(y)\|_2\ge c_0\]

for absolute \(C_0,c_0>0\). Only the right list pays. This test uses a single noise scale. The larger cost \(W_s\) will let us choose that scale when we combine the tests.

\subsection{A smooth matching potential}\label{a-smooth-matching-potential}

Match the lists optimally. Within each class choose a convex function \(h\) with \(y_i\in\partial h(x_i)\). Indeed the inequalities for its values \(h_j\ge h_i+\langle y_i,x_j-x_i\rangle\) have no positive cycle by optimality under cyclic exchanges. Take longest path values with a free start and then the maximum of the supporting planes.

Let \(p(z)\) minimize \(h(u)+|u-2z|^2/2\). The function

\[ f(z)=\tfrac12((h+|\cdot|^2/2)^*(2z)-|z|^2)\]

has gradient \(p(z)-z\), with \(*\) denoting convex conjugacy. Monotonicity gives \(|p(z)-p(w)|^2\le 2\langle p(z)-p(w),z-w\rangle\), so this gradient is 1-Lipschitz. At \((x_i+y_i)/2\) it equals \((x_i-y_i)/2\). Integrating along the segment gives

\[ f(x_i)-f(y_i)\ge |x_i-y_i|^2/4,\qquad
 |\nabla f(x_i)|,\ |\nabla f(y_i)|\le |x_i-y_i|.\]

\subsection{A one-sided prediction}\label{a-one-sided-prediction}

For standard noise \(G\) replace its density \(\phi\) by a density \(K\) with Fourier support in a ball of radius \(C\sqrt k\) such that

\[ \int(k+|v|^2)|K(v)-\phi(v)|\,dv\le C.\]

Indeed use angular frequencies and the unitary transform. Multiply the transform of \(\sqrt\phi\) by an even smooth radial cutoff equal to one up to \(A\sqrt k\) and zero after \(2A\sqrt k\). Take the inverse transform \(h\) and normalize it in \(L_2\). Before normalization the errors in the transform and its first derivatives in \(L_2\) are \(O(e^{-ck})\) by Gaussian tails for large absolute \(A\). Normalizing retains this bound with a smaller \(c\). Plancherel and Cauchy-Schwarz give the claim for \(K=h^2\).

Use the prediction \(u\) for the right list at scale \(s\). For a candidate point \(z\) and an observation \(w\) define

\[ H(z,w)=f(u(w))+\langle\nabla f(u(w)),z-u(w)\rangle
                    +|z-u(w)|^2/2.\]

Then \(0\le H(z,w)-f(z)\le |z-u(w)|^2\). With \(K_s(v)=s^{-k}K(v/s)\) put \(P(z)=\int K_s(z-w)H(z,w)\,dw\). The total excess on the right list is at most \(V_s(y)^2+Cns^2\) by the weighted approximation and clipping. On the left the excess is nonnegative. Hence \(\sum_i(P(x_i)-P(y_i))\ge D^2/8\) for large enough \(C_0\).

\subsection{Undoing the Gaussian average}\label{undoing-the-gaussian-average}

Let \(G'\) be an independent standard Gaussian and put

\[ g(z)=\mathbb E_{G'}\int K_s(z+i\sigma G'-w)
                        H(z+i\sigma G',w)\,dw,\]

using the complex bilinear extension of the polynomial in the first variable. This real function satisfies \(\mathbb E_G g(z+\sigma G)=P(z)\). Indeed \(G+iG'\) is invariant under scalar rotations. Averaging over the angle gives the constant term of an entire function. To justify the integrals and estimate the gradient, for real \(t\) we have

\[ \int (1+|v|^3)(|K(v+it)|+|\nabla K(v+it)|)\,dv
       \le C^k e^{C\sqrt k |t|}.\]

To see this, the transform of \(h(\cdot+it)\) gains the multiplier \(e^{-\langle t,\xi\rangle}\). The \(L_2\) norms of this product and of its products with \(\xi_j\), including frequency derivatives through order two, are bounded by a fixed polynomial in \(k,|t|\) times \(e^{2A\sqrt k|t|}\) by the cutoff and Gaussian formula. Apply Plancherel to these products and Cauchy-Schwarz to \(h^2\) and its derivatives. This also proves integrability with the additional real Gaussian shift, since \(f\) grows at most quadratically.

We obtain

\[ |\nabla g(z)|\le B(|\nabla f(z)|+s),\qquad
 B=\exp(Ck(1+b^2))\le n^{1/10}.\]

In detail, subtract the constant \(f(z)\) inside the differentiated integral at the evaluation point. The integral of the shifted kernel is one by its Fourier transform at zero. With \(v=(z-w)/s\), \(t=bG'\) and \(J=1+|v|+|t|+4\sqrt k\), the remaining polynomial is bounded by \(CsJ(|\nabla f(z)|+sJ)\) and its derivative by \(C(|\nabla f(z)|+sJ)\). The preceding integral bound and \(C\sqrt k b |G'|\le |G'|^2/4+C^2kb^2\) suffice. Choose \(\alpha\) small after fixing the absolute constants.

Sum the class-specific \(g\) on the shuffled observations. Gaussian Poincare and independence bound the variance on either input by

\[ C\sigma^2 B^2(D^2+nk\sigma^2+ns^2)=o(D^4),\]

uniformly since \(D^2\ge ns^2\) and \(kb^2=\alpha\log n\). Threshold halfway between the expectations and apply Chebyshev. Total variation is at most the distance between square roots. Only the separating test depends on the matched pair.

\section{Permuting rows of unordered samples}\label{sec:18}

\begin{statementblock}{Theorem}{rows}{Rows of unordered samples}

Fix \(a\ge1\) and \(0<\gamma<1\). Put \(n\) vectors of \(\mathbb R^k\) in rows of lengths in \([m,m^a]\), with \(\log n\le m^\gamma\). Allow arbitrary permutations inside each row, independent elements of a common finite \(H\le O(k)\) of order at most \(m^a\) at each entry, and any subgroup of the permutations of whole rows preserving their lengths. The quotient has Euclidean distortion \(O_{a,\gamma}(\sqrt{nk})\) in dimension polynomial in \(nk\).

\end{statementblock}

One row gives the unordered sample theorem, even with polynomially many internal orientations. Equal rows can be as short as \((\log n)^{1+\epsilon}\) for any fixed \(\epsilon>0\). Counting all the internal permutations would cost a logarithm. Conversely, an observation accurate enough to distinguish two unordered rows can cost too much when repeated over all scales of the outer action. We give the observer separate precisions for these two tasks.

Constants below may depend on \(a,\gamma\). The log order of the group \(G\) is at most \(2an\log m+(n/m)\log n\). Thus \(k>\alpha\log m\) or bounded \(m\) is covered by the orbit theorem. For clarity, its finite group construction gives polynomial dimension whenever the log order is polynomial in the original dimension. In the local approximation lemma use the sorted distances to all group translates with repetitions. These are \(2\)-Lipschitz by conjugation and include the quantile radii since every atom has the same multiplicity. The number of functions is at most exponential in the polynomial parameter, and the Gaussian budgets are polynomial. Keep the barycenter separately. Henceforth \(m\) is large and \(k\le\alpha\log m\), \(b^2=\alpha\log m/k\), with \(\alpha\) small.

\subsection{A row with prescribed colors}\label{a-row-with-prescribed-colors}

Give each entry a color in an \(H\)-set. A motion from position \(i\) to \(j\) by \(h\) must satisfy \(hc_i=c_j\). Write \(K\) for the subgroup preserving the colors, \(I\) for its kernel on rows. Two rows admit an internal alignment respecting colors precisely when their multisets of color orbits agree. We may put their colors in the same order and orientation, with any ambiguity absorbed by the internal group.

For prediction within each row replace each entry by all its lifts \((hx_i,hc_i)\), \(h\in H\), and divide the squared cost including the floor by \(|H|\). Give the predictor the lifted color. Add the squared costs across rows to define \((V_s^c)^2\), and take the same supremum as before for \(W_s^c\). Omit the superscript for one common trivial color, still giving the row. The norm of each lifted velocity gains \(\sqrt{|H|}\), exactly canceled by normalization. Each class has at most \(m^{2a}\) labels. In particular on intervals of \(O(\log m)\) scales,

\[ \sum_s W_s^2/s^2\lesssim n\log m,\quad W_s^c\le W_s .\]

For two comparable rows the lifted matching cost squared divided by \(|H|\) equals the minimum original squared cost under allowed internal alignments. An alignment induces a lifted matching. Conversely the fractions of lifts paired from \(i\) to \(j\) give a doubly stochastic matrix supported on admissible edges, each charged at least the best cost on that edge. Decompose the matrix into permutations by successively removing a positive matching with minimum edge weight, using Hall\textquotesingle s theorem.

Use an optimal matching induced by an alignment. Average its potentials over \(H\) acting on argument and color together. All midpoint gradients persist since the matched pairs are stable under this action. The clipped posterior mean is equivariant and the kernel is radial. Thus the sum of the noisy scalar tests on the original entries is invariant and has expectation gap at least \(D^2/8\) when the row distance \(D\) exceeds \(C_0\) times the right row\textquotesingle s cost \(V_s^c\). Only the original noises are independent.

Here the error on either row is at most \(n^{-6}\). Indeed, with \(l\) the row length, \(\sigma=bs\) and \(p=20\log n\), the centered test has \(L_p\) norm at most

\[ C\sqrt p\,\sigma B\big(D+\sigma(\sqrt{lk}+\sqrt p)+\sqrt l s\big).\]

Join two independent standard Gaussian lists by \(Z\cos t+Z'\sin t\) for \(0\le t\le\pi/2\). Jensen and integration of the derivative give the bound by the gradient estimate, since the velocity is an independent standard Gaussian at each time. We used the Gaussian norm bound \(\|\ |Z|\ \|_p\le C(\sqrt{lk}+\sqrt p)\), by the chi-square tail. Take \(\alpha\) so \(B\le m^{(1-\gamma)/8}\). Dividing by \(D^2\) gives \(O(B\log m\sqrt{p/m})=o(1)\) since \(D\ge\sqrt l s\). Apply Markov\textquotesingle s inequality at half the gap.

\subsection{Directions fixed by small motions}\label{directions-fixed-by-small-motions}

For each \(t>0\) let \(P_t=P_t(x)\) project onto the common fixed space \(E_t\) of the elements moving \(x\) by at most \(t\). Let \(K_t\) be the pointwise stabilizer of \(E_t\) in \(G\). It has exactly \(E_t\) as fixed space. Take as colors the coordinate maps \(c_i:E_t\to\mathbb R^k\), \(u\mapsto u_i\), with \(H\) acting by postcomposition. Thus \(K_t\) is exactly the group preserving these colors. Relabeling by \(G\) transports the subspace and group and applies a common change of domain to the colors.

Put \(M=n^{a+4}\). We have

\[                    \|x-P_t x\|\le M t.\]

Indeed make a graph on the positions \((i,h)\) of the lifted list. Each small motion induces a permutation of the positions, joining entries differing by at most \(t\): if it moves \(i\) to \(j\) by \(g_i\), join \((i,hg_i)\) to \((j,h)\). Along a simple path the total error is at most \(n|H|t\). The group generated by the motions preserves components. Averaging the original list over that group gives \(P_t x\) and moves each entry by at most \(n|H|t\), as asserted.

The nested spaces have at most \(nk\) dimension drops, counting multiplicity, including drops at zero. Write \(\rho_j(x)\) for the first radius giving codimension at least \(j\), omitting unattainable indices. Each function is invariant and \(2\)-Lipschitz because each displacement is. At fixed \(t\) the space is locally constant where \(t\) avoids these values. Indeed the small elements at \(x'\) lie between the small elements at \(x\) at thresholds \(t\pm2\|x-x'\|\), and equal dimensions in a nested chain force equality.

\subsection{How much precision to spend on whole rows}\label{how-much-precision-to-spend-on-whole-rows}

Fix the colors. Let \(R=\sqrt n s\) and let \(\mu_z(u)\) be the fraction of \(K/I\) moving the image of \(z\) in the internal quotient by at most \(u\). This orbit has the same ball masses at every center, with multiplicities. Write \(J=\lfloor(\log_2 n)/5\rfloor\) and form

\[ T_s(z)=n^{9/10}+\sum_{j,l=0}^J 2^{-j-l}
 \log\frac{\mu_z(2^{j+5}R)}{\mu_z(2^{j-l-4}R)} .\]

The two indices allow distant competitors and progressively finer nets. Replace \(T_s\) by the Lipschitz majorant

\[ Q_s(z)=\sup_w (T_s(w)-C n\,n^{1/4}\|z-w\|/R).\]

Indeed \(\log|K/I|\le(n/m)\log n\le n\), so \(T_s\le Cn\). Only points within \(R/n^{1/4}\) matter. Since internal quotient displacements are \(2\)-Lipschitz, \(Q_s\) is bounded by the same expression with numerator radii doubled and denominator radii halved. It is invariant under \(K\).

We will use \(K=K_t(x)\) and \(z=(1-P_t)x\), \(M^{12}s\le t\le2M^{12}s\). At all radii in this enlarged sum the ratios are unchanged if computed on \(x\) using the full uncolored row orbit. Indeed each row permutation counted there has a lift moving \(x\) by less than \(t\), necessarily in \(K\). Conversely \(K\) fixes \(P_t x\), so the displacement is unchanged. The common normalizing factor cancels in ratios. Consequently on any interval of \(O(\log n)\) dyadic scales, uniformly in \(t\),

\[                   \sum_s Q_s(z)\lesssim n .\]

For each \(j,l\) the logarithms telescope with multiplicity at most \(l+11\) and total at most \((l+11)(n/m)\log n\). The baseline cost \(O(n^{9/10}\log n)\) also fits.

\subsection{What is reported}\label{what-is-reported}

Take a partition in the variable \(\log_2 Q_s\) with nonnegative weights of squared sum one at integers, using cosine and sine of \(\pi/2\) times the fractional part at the two neighboring integers. In the summand for integer \(i\) use \(Q=2^i\), so \(Q_s/2\le Q\le2Q_s\) on its support. Report the following independently across rows, then shuffle by \(K/I\).

Use the same coordinates for all rows of a given color type. For a row use the quotient net and squared partition described below, for its internal group at radius \(L=m^{10(a+1)}s\). Sample a center according to the squares of its weights and report its label. Align the row \(u\) within \(L/10\) of its lift. Let \(P\) be the fixed projection at that center for internal moves of length at most \(L\), and \(B\) the internal pointwise stabilizer of its range. Report independently

\[       Pu+\tau Z,\quad g(1-P)u+bs Z',\qquad
       \tau=cR/\sqrt Q ,\]

with full independent standard Gaussian lists and \(g\) uniform in \(B\). The constant \(c>0\) is small. Two allowed alignments differ by an element moving the center by at most \(L/5\), hence in \(B\). The law is well defined. As before \(B\) just augments the colors by the coordinate maps on the fixed space. The first mean is nonexpansive between any two rows using the same label. Indeed their optimal internal alignment moves the center by at most \(4L/10\), so belongs to \(B\).

Let \(F_s^K(z)\) be the direct sum of the square roots of these laws multiplied by the partition weights at \(z\). It has norm one. To ensure covariance under relabeling, take the normalized direct sum over all relabelings by \(G\), transporting colors with the list. For each labeling choose one common row model for each color type, identifying rows by allowed internal alignments. Ambiguity within this type is absorbed by internal invariance. The estimates below are uniform in these choices.

\subsection{Testing a whole list}\label{testing-a-whole-list}

We claim for a large constant \(C_1\) that

\[ \min_{g\in K}\|x-gy\|\ge C_1 W_s^c(y)
 \quad\Longrightarrow\quad \|F_s^K(x)-F_s^K(y)\|\gtrsim1 .\]

It suffices to separate the laws in each summand used by both inputs, since the squared distance of weighted unit vectors is the squared difference of weights plus their product times the squared distance of the unit vectors.

Condition on the true permutation and the reported labels. Allow assignments on either side only if all labels have positive weight for the assigned rows. At each slot compare every pair from opposite lists by the second observation whenever their projected distance modulo \(B\) exceeds \(C_0\) times the original right row cost \(V_s^c\). This suffices for the row test. Giving the extra colors only helps and subtracting \(Pu\) is a translation known on each augmented color by evaluation at \(Pu\) for the right row. Eliminate assignments losing any comparison. With probability at least \(1-n^3 n^{-6}\) the true assignment survives.

Choose a survivor minimizing the sum of squared residuals in the first observations. On the good event, for each surviving opposite assignment the total second distance is at most \(C_0 W_s^c(y)\) in Euclidean sum. Internal alignments in \(B\) fix the first means. Thus their concatenated difference \(v\) has norm at least \(C_1 W_s^c(y)/2\ge R\) when \(C_1>2C_0\). A wrong decision requires \(2\tau\langle Z,v\rangle\ge\|v\|^2\) for such a difference, with \(Z\) independent of the eliminations.

Consider the shell \(D=2^jR\le\|v\|<2D\). The corresponding opposite assignments in the internal quotient lie within \(3D\) of the true point, by the same alignments. Their first means are a contraction on this subset. For \(0\le j,l\le J\) a maximal \(2^{-l}D\)-separated set in this subset has log size at most \(2^{j+l}2Q\). Indeed disjoint balls of radius \(2^{-l-2}D\) in the opposite orbit lie in a ball of radius \(8D\) about one of its points. Use the mass ratio defining \(T_s\) at the opposite input and \(Q_s\le2Q\).

Join each difference to nearest net approximants at these successive resolutions, starting at zero and ending at the difference itself. Links at level \(l\) have length at most \(4D2^{-l}\) and log count at most \(4Q2^{j+l}\). The last links have length at most \(D2^{-J}\) and log count at most \(n\). By the one-dimensional Gaussian tail and a union bound, simultaneously on these shells with probability at least \(0.99\),

\[ |\langle Z,v\rangle|
 \lesssim D\left(\sum_{l=0}^J2^{-l}\sqrt{Q2^{j+l}}
                           +2^{-J}\sqrt n\right)
 \lesssim D\sqrt{Q2^j}.\]

Indeed taking ten times the indicated standard deviation multipliers makes the exceptional probabilities summable in \(j,l\), since \(Q\ge n^{9/10}/2\). For all larger shells at once use \(|\langle Z,v\rangle|\le10\sqrt n\|v\|\) for at most \(e^n\) candidates. As \(2^J\sqrt Q\gg\sqrt n\), choosing \(c\) small suffices throughout. This proves the claim by total variation.

\subsection{Adding the costs of the two observations}\label{adding-the-costs-of-the-two-observations}

Set \(A_s^K(z)=W_s^c(z) F_s^K(z)\). Its lift is Lipschitz with constant at most \(C\sqrt{nk}\) and norm at most \(C\sqrt{nk}s\). Use the actual colors of \(P_t(x)\), \(z=(1-P_t)x\) and velocity \(u=(1-P_t)v\). Let \(S_h(x)\) project onto the vectors fixed by the uncolored internal motions moving \(x\) at most \(h\). Set \(h=s/m^{10(a+1)}\). The local speed is at most a constant times

\[ \left(n^{7/20}\sqrt k+\sqrt{kQ_s(z)}+
        m^{-2}\sqrt{nk}\right)\|u\|
   +\frac{W_s(x)}{bs}\|(S_h-S_{2L})v\| .\]

These bounds apply to upper directional difference quotients. The scale partition costs \(O(n^{1/4+1/10}/R)\) before multiplying by the weight, by differentiating the logarithm above its floor. The weight itself costs \(O(\sqrt k)\). For each precision the final shuffle only contracts distances between square roots by Cauchy-Schwarz. Before shuffling the row square roots tensor together, so squared speeds add by unit norms. Sampling the centers costs at most \(C m^{2a}/L\) times speed by the partition estimate below, and the first means cost \(C/\tau\). These bounds, and \(C/(bs)\) for the second observation, already give the global Lipschitz estimate for arbitrary fixed colors since \(Q_s\lesssim n\).

For the saving in the second observation work in one aligned row. Internal motions of \(x\) up to \(2L\) preserve the colors, since \(2L<t\). For color-preserving motions the displacement is the same at \(z\). Thus motions moving a row center by at most \(L\) fix the transported range of \(S_{2L}\), so the second observation ignores this range. Conversely all internal motions of that row of length at most \(h\) at \(x\) move the center by less than \(L\) and belong to \(B\). At the row of \(S_h z\) the derivative on the complement of \(S_h\) vanishes by invariance and averaging. These projections act row by row since each component of a short internal motion is itself allowed. By the graph estimate within the row the change of argument is at most \(m^{3a}h\), and the Gaussian second derivative bound is \(C/(bs)^2\). This costs at most \(Cm^{-2}/s\) in operator norm. Finally the range of \(P_t\) lies in that of \(S_{2L}\), and subtracting \(P_t x\) preserves the colored risk by translation within each lifted color. This proves the speed bound.

Smooth \(A_s^K\) in its argument by an invariant radial probability kernel supported in the ball of radius \(s/M^3\), using the kernel below. This changes values by \(O(\sqrt{nk}s/M^3)\) and gives second derivative at most \(CM^4/s\). The same speed bound holds up to constants at the original point. Indeed the changes in the weight and in \(Q_s\) are negligible by their Lipschitz bounds. At every perturbed point the same inclusions between motions of length \(h,L,2L\) hold with the original \(S_h,S_{2L}\) by the slack \(L/5\) in aligning twice. The additional error in distance to the projected row is at most \(s/M^3\).

\subsection{The map}\label{the-map}

For each dyadic \(s\) take the mean square over uniform \(t\in[M^{12}s,2M^{12}s]\). Put \(P=P_t\), \(K=K_t\), \(z=(1-P)x\). Use for \(A\) the smoothed map above together with an orthogonal summand \(s\) times the square root density of \(z+sZ\) shuffled by \(K\). This last summand has speed at most constant times \(\|(1-P_t)v\|\) and Hessian at most \(C/s\). Its role is to detect very small changes in the directions fixed by short motions. Form

\[ U_{s,t}(x)=w_t(x)[A(z)-A(0)] .\]

The cutoff \(w_t\) is zero when some \(|t-\rho_j(x)|\le M^4s\) and one if every such gap exceeds \(4M^4s\). Start with the minimum over \(j\) of linear ramps from zero at \(2M^4s\) to one at \(3M^4s\), using one for the empty minimum. Smooth in the ambient space with a radial probability kernel of radius \(M^4s/4\). This gives first and second derivative bounds \(C/(M^4s)\) and \(C nk/(M^4s)^2\). Indeed a kernel proportional to \((1-|v|^2)_+^3\) on the unit ball has first derivative of integral norm \(O(nk)\) by radial integration.

We must put the values in common coordinates. Even a group element preserving \(E_t\) as a set need not fix it pointwise. Use centers in a maximal \(t/100\)-separated net of the \textbf{quotient} at this scale with one lift chosen per center. Use a nonnegative partition \((\beta_j)\) with sum of squares one, supported within \(t/10\) of the centers, with lifted first and second derivatives as a vector of norms at most \(C M^2/t\) and \(C M^4/t^2\), respectively. To keep the mean square measurable, use a fixed net dilated by \(t\). Here are details of existence. Take the positive part of one minus 20 times distance to the center divided by \(t\), raised to power \(p=10nk\), then normalize in second norm. At most \(21^{nk}\) centers occur nearby by lifting to one ball and comparing volumes, and the normalizing denominator is at least \(2^{-p}\). Hölder bounds the derivative before normalization by \(20p/t\) times \(21^{nk/(2p)}\) times that denominator to power \(1-1/p\). Thus the normalized vector is \(O(p/t)\)-Lipschitz. Smooth the lift with the same radial kernel at radius \(c t/p\) for small absolute \(c\), and normalize again. The norm before this last step stays above \(1/2\) and the claimed bounds follow by the product rule. The first derivative is \(O(p/t)\), also for the row net with its own dimension and radius.

For each positive center weight transport \(x\) by some \(g\in G\) to within \(t/10\) of the chosen lift. Compute \(U_{s,t}\) there, recording the transported subspace as an orthogonal label, and multiply by \(\beta_j\). Use separate summands for separate centers. Two choices of alignment differ at the transported point by a motion of length at most \(t/5\), so they have identical subspaces and give identical values by \(K\)-invariance. Locally one can keep the alignment fixed using the same observation with \(t/10\) relaxed to \(t/6\). There are only finitely many possible subspaces for a finite group. These definitions thus give invariant smooth blocks, also through a change of subspace because of \(w_t\). Take their Hilbert sum over \(s\), together with projection onto the global fixed space.

\subsection{Upper bound}\label{upper-bound}

For \(r=s/M^{12}\) apply the speed bound with velocity \(P_r v\). Each orthogonal difference of successive global projections contributes to the first term only on \(O(\log n)\) dyadic scales. Its squared coefficient sums to

\[ O(n^{7/10}k\log n+kn+m^{-4}nk\log n)=O(nk)\]

by the precision estimate. The internal and global projections need not commute. Nevertheless

\[ \|(S_h-S_{2L})P_r v\|\le\|(S_{h/2}-S_{4L})v\| .\]

Indeed every product of the motions defining \(P_r\) moves \(x\) by at most \(2Mr\), by the graph bound and fixation of \(P_r x\). Conjugation preserves the full internal group and changes displacements by at most \(4Mr<h/2\). Thus each such product sends the range of \(S_{4L}\) into that of \(S_{2L}\) and its inverse sends the range of \(S_h\) into that of \(S_{h/2}\). Average and use orthogonality. Each internal projection difference now contributes on only \(O(\log m)\) scales. Its squared coefficient sums to \(O(n\log m/b^2)=O(nk)\).

On \((1-P_r)v\) the derivative at \((1-P_t)P_r x\) vanishes by averaging over the small motions defining \(P_r\). At the actual point it costs at most \(CM^4s^{-1}\|x-P_r x\|\|v\|\) by the Hessian bound. Let \(\rho\) be the largest positive drop radius at most \(r\). Then \(\|x-P_r x\|\le M\rho\) by the graph estimate, with zero error if none exists. Sum \((M^5\rho/s)^2\) over \(s\ge M^{12}\rho\) and then over at most \(nk\) radii.

Differentiating either the center weights or the cutoff costs at most \(C M^{-3}\min(1,\|z\|/s)\|v\|\) by the bounds on \(A_s^K\) and its value. Now take the last positive drop \(\rho\le t\). Again \(\|z\|\le M\rho\). For each radius the sum of \(\min(1,M^2\rho^2/s^2)\) over \(s\ge\rho/(2M^{12})\) is \(O_a(\log n)\). This absorbs the weights\textquotesingle{} cost. All these bounds hold uniformly for a choice of \(t\) at each scale. Integrate on straight segments for finite sums and pass to all scales by monotone convergence, using zero as base point.

\subsection{Lower bound}\label{lower-bound}

Align optimally, put \(v=y-x\), \(\delta=\|v\|>0\), and take dyadic \(R_0\in[M^3\delta,2M^3\delta)\). At each \(s\ge\delta/M^2\) at least half the choices of \(t\) have every drop radius at \(x\) more than \(5M^4s\) away from \(t\), by a union bound. On these choices the two cutoffs equal one and the subspaces agree. For a center used on both sides one can use the same alignment, so the unweighted distance between the two centered values there is the same as computed in the original coordinates. Denote these values by \(A,A'\). The total squared distance at this \(t\) is

\[ c\|A-A'\|^2+(1-c)(\|A\|^2+\|A'\|^2)\ge\tfrac12\|A-A'\|^2,
 \quad c=\langle\beta(x),\beta(y)\rangle\in[0,1].\]

Indeed separate centers are orthogonal and common alignments transport the observations isometrically. In \(A-A'\) the two zero-list terms cancel. For unit vectors and nonnegative weights we use \(\|aF-a'F'\|\ge \max(a,a')\|F-F'\|/2\) by the triangle inequality. Put \(h=(1-P_t)v\). The distance between the centered lists modulo \(K\) equals \(\|h\|\): all admissible squared costs lose exactly \(\|P_t v\|^2\).

First suppose \(\|(1-P_{R_0})v\|\ge\delta/4\). Take the dyadic scale immediately before the first crossing of \(\delta/(4C_1)\) by \(W_s(y)\) from below. By the factor four bound its value lies in \([\delta/(16C_1),\delta/(4C_1)]\). In particular \(s\ge\delta/M^2\) for sufficiently large \(n\), so \(t\ge R_0\) and \(\|h\|\ge\delta/4\).

At these good choices of \(t\), giving the colors changes \(W_s(y)\) by at most a factor two. Two noiseless lifts of \(y\) in one row closer than \(t/10\) must have the same color. For distinct entries use the exchange with the relative rotation in one direction and its inverse in the other. For the same entry use the relative rotation alone. This moves \(y\) by at most \(\sqrt2\,t/10\), hence \(x\) by less than \(t\), so preserves the colors. Thus at each noise scale \(s'=2^js\le2\sqrt{1+k}s\) needed in the supremum, the nearest noiseless lift predicts the color except on \(|Z_1|\ge M\) for a standard Gaussian vector \(Z_1\) in \(\mathbb R^k\). Using that color\textquotesingle s clipped rule costs at most \(C n(s')^2\mathbb E[(k+|Z_1|^2){\bf1}_{|Z_1|\ge M}]\) extra, negligible against the floor. Subtracting \(P_t y\) preserves the colored risk. Thus the whole-list test gives norm difference of order \(\delta\) before smoothing. The smoothing errors are \(o(\delta)\), leaving at least \(c'\delta\).

Otherwise decompose \(P_{R_0}v\) into its global fixed part and the nonzero differences \((P_R-P_{2R})v\) for dyadic \(R\ge R_0\). For each such difference take \(s=R/2^{\lceil 2\log_2 M\rceil}\) and use the additional summand with \(\sigma=s\). We have \(s\ge M\delta/2\) and \(t>2R\). Let \(u\) be the unit direction of the difference. The centered Gaussian observation before shuffling is \(Z'=z+\lambda h+\sigma Z\) at parameter \(0\le\lambda\le1\). The bounded test

\[             B(Z')=\sin(\langle u,Z'-z\rangle/\sigma)\]

can be evaluated after shuffling up to probability \(M^{-20}\). Indeed realign the observed list by \(K\) to be nearest to \(z\). On \(\sigma\|Z\|\le R/4\) any resulting relative motion moves \(z\) by at most \(2(\delta+R/4)<R\), hence moves \(x\) by the same amount since it fixes \(P_t x\). It therefore fixes \(u\). The exceptional probability follows from Gaussian tails in \(nk\) dimensions and \(R/\sigma\ge M^2/b\). Average over ties to get an invariant test \(B'\). The error in the derivative of its expectation relative to \(B\) is at most \(2M^{-10}\delta/\sigma\) by pairing \(B'-B\) with the Gaussian score \(\langle h,Z\rangle/\sigma\). The change of expectation of \(B\) itself is \(e^{-1/2}\sin(\|(P_R-P_{2R})v\|/\sigma)\). Since its weight is \(s=\sigma\) and the sine argument is at most one, the weighted distance is at least

\[           c''\|(P_R-P_{2R})v\|-O(M^{-10}\delta)\]

by Cauchy-Schwarz on the sum and difference of the square roots. Taking mean squares over good thresholds and summing the distinct scales in squares absorbs the errors from at most \(nk\) differences. Together with the global fixed part this proves the lower bound.

\subsection{Target dimension}\label{target-dimension}

At scale \(s\) the full block, taking the mean square over thresholds, has norm at most \(CMs\), first derivative at most \(CM\) and second derivative at most \(CM^4/s\) by the preceding product bounds. The estimates pass through the integral by dominated convergence.

Insert a scalar cutoff equal to one if any drop radius is in \([s/M^{20},2M^{12}s]\), tapering linearly to zero at \(s/(2M^{20})\) and \(4M^{12}s\). Use the maximum of these ramps. Each radius activates \(O_a(\log n)\) scales. Where the cutoff is below one the last positive drop \(\rho\le t\) satisfies \(\rho<s/M^{20}\) if it exists. The centered map vanishes to first order at zero by averaging over \(K\) on the complement of \(E_t\). Thus its value and derivative, including the smooth weights, are bounded by \(CM^6\rho^2/s\) and \(CM^5\rho/s\) by the graph estimate. The omitted part has derivative at most \(CM^6\rho/s\), using the cutoff slope \(O(M^{20}/s)\). Sum the squares over \(s>M^{20}\rho\) and then over the at most \(nk\) positive radii. Integrating on segments gives Lipschitz error \(o(1)\), including at the corners of the ramps by absolute continuity.

Apply the local approximation lemma with the ramps as weights and the smooth blocks divided by \(CMs\) as vectors. Its proof also applies to vectors of norm at most one: localization uses only the upper bound, and the net includes actual values and derivatives. The common list consists of the drop radii. All parameters, including inverse accuracy to keep a fixed fraction of the lower bound after restoring the factor \(CM\), are polynomial in \(nk\). Keep the global projection separately.

\section{Arbitrary representations of simple groups}\label{sec:19}

\begin{statementblock}{Theorem}{simple}{Simple and symmetric groups}

In every orthogonal representation in real dimension \(d\) of a finite simple group, a finite quasisimple group or a symmetric group, the quotient embeds in Euclidean space of dimension polynomial in \(d\) with distortion \(O(\sqrt d)\).

\end{statementblock}

\subsection{Parity at the first collision}\label{parity-at-the-first-collision}

Add one coordinate family to the embedding for full exchanges. Assume \(n\ge2\). Write \(l(x)=\min_{i<j}|x_i-x_j|\). At each dyadic \(R\), give the observation below weight \(R\psi(l(x)/R)\), where \(\psi\) is Lipschitz, takes values in \([0,1]\), equals one on \([1,2]\) and vanishes outside \([1/2,4]\). Use the square root density of the list with independent Gaussian noise of standard deviation \(R/(100\sqrt{\log(2n)})\) in each coordinate, shuffled by a uniform \textbf{even} permutation. This defines a map on the alternating quotient. Its Lipschitz cost is \(O(\sqrt{\log(2n)})\) by Gaussian differentiation, since at most a constant number of weights occur at either endpoint and \(l\) is \(2\)-Lipschitz. The lifted unit vectors have the two derivative bounds of the approximation lemma with parameter \(O(\log(2n))\) by the same Gaussian estimates. The single function \(l\) witnesses the support condition.

Write \(D_+\) for the distance under even exchanges. If \(D\ge D_+/20\), the unordered map suffices. Otherwise an optimal unrestricted alignment is odd. Composing with the closest transposition of \(x\) gives \(D_+\le D+\sqrt2\,l(x)\), so \(D<l(x)/10\). Choose \(R\le l(x)<2R\). From either noisy input assign each observation to the closest original point in \(x\). In the odd alignment each point of \(y\) moved by less than \(l(x)/10\). Every wrong assignment therefore requires a one-dimensional Gaussian excursion of at least \(0.4l(x)\) in the direction of some competing point. A union bound over \(n^2\) comparisons gives error below \(1/10\). The parity of the inferred assignment distinguishes the laws with total variation at least \(4/5\) (declare any fixed answer on a failed bijection). The weight at \(x\) equals \(R\). The weighted unit vector inequality therefore gives a lower bound by a constant times \(D_+\). Apply the approximation lemma to this family with small fixed error relative to \(D_+\), retaining the previously compressed unordered map. The same argument restricts to any invariant subspace.

\subsection{The dimension dichotomy}\label{the-dimension-dichotomy}

Pass to the image and, for a nontrivial quasisimple image \(Q\), use \href{https://arxiv.org/pdf/1802.01904\#page=32}{Green, Propositions A.5 and A.6}. A proper normal subgroup of a quasisimple group is central, since a subgroup surjecting onto the simple quotient together with the center contains every commutator. Thus any nontrivial image is again quasisimple. Outside the alternating groups and their central covers, \(\log |Q|\lesssim\log^2(2d)\lesssim d\) by the faithful complex representation obtained by complexification. The finite orbit construction and compression used above apply. A cyclic simple group of arbitrary order is covered by the abelian case of the orbifold dimension bound with the finite alternative count one.

If the simple quotient is \(A_n\) with \(n\ge16\) and \(Q\) is a proper central cover, Green\textquotesingle s Proposition A.6(4)-(5) gives the double cover and \(d\ge 2^{\lfloor(n-2)/2\rfloor}\), so the order bound again suffices. For \(Q=A_n\) with \(n\ge16\), either \(d\ge n(n-3)/2\), in which case \(\log |Q|\lesssim d\) again, or every complex irreducible constituent is trivial or the standard representation. The one-dimensional constituents are trivial by perfectness. These representations have real models. Indeed an invertible complex intertwiner between the complexification and the indicated real models has real and imaginary parts whose real linear combination is invertible, by the determinant polynomial. Taking its orthogonal polar part preserves intertwining. The action thus consists of a fixed summand and \(k\) copies of the sum-zero subspace, with \((n-1)k\le d\). The latter fit into the even exchange model with \(nk\le 2d\). Use a Euclidean direct sum, normalizing each lower constant to one. Bounded \(n\) needs only the finite orbit bound.

For an arbitrary \(S_n\) action first quotient by \(A_n\). An involution \(T\) acts isometrically on the intermediate space. For its embedding \(f\) use \((f(x),f(Tx))/\sqrt2\), so \(T\) now swaps two Euclidean summands without increasing distortion. In orthogonal sum and difference coordinates keep the sum and send the difference \(z\) to \(zz^\top/|z|\), with value zero at zero. The squared distance in this coordinate replaces \(|\cos\alpha|\) by \(\cos^2\alpha\) in the cosine formula for distance modulo sign, hence lies between one and two times the original squared distance. This preserves polynomial dimension and proves the assertion.

\section{Any number of nested exchanges}\label{sec:20}

\begin{statementblock}{Theorem}{tree}{Nested exchanges}

Let a rooted tree have \(N\) leaves all at the same depth and a common branching number at each level, allowed to vary between levels. Attach a vector of \(\mathbb R^k\) to every leaf. Modulo all rooted tree automorphisms there is a Euclidean embedding in polynomial dimension of distortion

\[           O\left(\sqrt{N(k+\log\log(e^e N))}\right).\]

The constants are independent of the depth.

\end{statementblock}

In particular, for \(d=Nk\) this replaces the general squared cost \(O(d\log(ed))\) by at most \(O(d\log\log(e^e d))\) for this family. In the large branching case identified below the cost is \(O(d)\).

\subsection{Which level to use}\label{which-level-to-use}

Ignore unary vertices. From the leaves upward write \(b_i\ge2\) for the branching numbers and \(B_i=\prod_{j\le i}b_j\), with \(B_0=1\). The log order per leaf is at most \(\sum_i(\log b_i)/B_{i-1}\) by counting independent choices at the \(N/B_i\) vertices at each level. Put \(L=\log(e^e N)\). Take the first level \(i\) with \(b_i\ge L^2\), if one exists. Earlier terms sum to at most \(4\log L\) by geometric decrease of \(1/B_{j-1}\). Later terms sum to at most \(2\log N/L^2\). Thus if there is no such level or \(\log b_i\le 4B_{i-1}\log L\), the finite group bound gives the claimed estimate directly.

Otherwise regard each subtree on \(B_{i-1}\) leaves as one entry of dimension \(kB_{i-1}\). Its internal group has log order at most \(4 B_{i-1}\log L<\log b_i\). There are \(n=N/B_{i-1}\) entries in rows of size \(m=b_i\) with \(\log n\le m^{1/2}\). All exchanges within each row are free, and the remaining tree acts by permuting whole rows. The combined estimate gives \(O(\sqrt{nk B_{i-1}})=O(\sqrt d)\) with polynomial dimension.

For example, take \(N=m\,2^{\lceil\sqrt m\rceil}\) planar entries in rows of length \(m\) with arbitrary inner and outer exchanges. Here \(m\) has order \((\log N)^2\). Apply the row theorem directly with \(\gamma=2/3\) to get squared cost \(O(N)\), even though \(\log(m!)\) exceeds every constant times the log number of rows.

The remaining loss is real in the estimates. At \(N=m\,2^m\) with the same two exchange levels, the inner order is too large to treat a whole row as one entry with polynomially many orientations. Conversely \(\log N\) exceeds \(m^\gamma\) for every fixed \(\gamma<1\), so the simultaneous testing argument does not apply. The tree bound still gives squared cost \(O(N\log\log N)\). This example gives no corresponding lower bound. Removing the loss for arbitrary permutation subgroups and for translations coupled to permutations remains open.

\section*{Contributions and review}
The author directed the research. OpenAI Codex developed
the mathematical arguments and wrote the manuscript.
A separate AI reader checked the arguments in this version.
Independent human review and formal verification are pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}